\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=23mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{27,44,57}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=linkink,
  citecolor=linkink,
  urlcolor=linkink,
  pdftitle={Breaking the 5/12 Sup-Norm Barrier for Bianchi Modular Forms and Number Fields with Complex Places},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Sup-norm bounds in the eigenvalue aspect at fixed level},
  pdfkeywords={Bianchi modular forms, Hecke-Maass cusp forms, number fields}
}
\newtheorem*{maintheorem}{Theorem}
\newtheorem*{bianchi}{Corollary}
\newtheorem*{coveringlemma}{Lemma}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\title{Breaking the 5/12 Sup-Norm Barrier for Bianchi Modular Forms and Number Fields with Complex Places}
\author{Qian Peng\thanks{Corresponding author.
  \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(F\) be an imaginary quadratic field. For an \(L^2\)-normalized spherical
Hecke--Maass cusp form on the full Bianchi quotient we prove
\[
  \|\phi\|_\infty \ll_{F,\epsilon} (1+\lambda_\phi)^{5/12-\delta+\epsilon}
\]
with an explicit \(\delta>0\), where \(\lambda_\phi\) is the hyperbolic Laplace
eigenvalue. Over every fixed number field with a complex place we improve the
fixed-level spectral exponent in Theorem~2 of Blomer, Harcos, Maga and
Mili\'cevi\'c. The bounds include all cusps and elliptic points, allow bounded
local spectral parameters and extend to spherical adelic newforms of trivial
central character at fixed squarefree level. At small displacements, sums and
differences of conjugates reduce the count to a family of lines on which a
quadratic equation has at most two solutions. In the Bianchi case a second
contribution at distances of order one requires cancellation. We obtain it
by adapting a signed second moment to hyperbolic three-space.
\end{abstract}

\section{Statement of the main theorem}\label{sec:1}

Let \(F\) be a fixed number field, \(O=\mathcal O_F\), \(d=[F:\mathbb Q]\),
\(F_0\) its largest totally real subfield, and \(m=[F:F_0]\). Write \(r_1\) and \(r_2\) for
the numbers of real and complex places, respectively. Assume \(r_2>0\), so \(m\ge2\).
Take one place from each conjugate pair and use ordinary absolute values, with
\(e_v=1\) at a real place and \(e_v=2\) at a complex place. Write
\(\mathcal H_v=\mathbb H^{1+e_v}\) and put
\[
  \begin{gathered}
    \mathcal H=\prod_{v\mid\infty}\mathbb H^{1+e_v},\qquad \Gamma=\mathrm{SL}_2(O),\\
    T_v=(1+\lambda_v)^{1/2},\quad B=\prod_v T_v^{e_v},\quad P=B^2 .
  \end{gathered}
  \tag{1}\label{eq:1}
\]
Here \(\lambda_v\) are the nonnegative Laplace eigenvalues for curvature \(-1\).
Write \(\lambda_v=e_v^2/4+\tau_v^2\). Thus at a complex place
\(\tau_v\) is twice the parameter in Blomer--Harcos--Maga--Mili\'cevi\'c~\cite[(8.1)]{BHMM}.
The product in~\eqref{eq:1} includes the square of each complex eigenvalue factor.
For the cuspidal constituents of Section~\ref{sec:10}, Blomer and
Brumley~\cite[Theorem~1]{BB} give
\(\lambda_v\ge e_v^2(1/4-(7/64)^2)>0\). Thus the shift by \(1\) changes
the spectral product of~\cite[(1.4)]{BHMM} by at most a fixed factor.

The saving depends only on \(d\) and \(m\). The integer \(K\) bounds
the orders of differentiation in the oscillatory sum.
\[
  \begin{gathered}
    a_0=2m-2,\qquad b_0=2a_0+2=4m-2,\qquad K=40md,\\
    \omega=(100K\,2^K)^{-1},\qquad \rho=\omega/(10^6K^2),\qquad \eta=\rho/(100d b_0^2),\\
    \ell=1/b_0+\eta,\quad L=B^\ell,\quad X=L^{1/d}.
  \end{gathered}
  \tag{2}\label{eq:2}
\]

\begin{maintheorem}
Let \(\phi\) be an \(L^2\)-normalized spherical Hecke--Maass cusp form on
\(\Gamma\backslash\mathcal H\), with product hyperbolic measure. For every \(\epsilon>0\) we
have
\[
  \|\phi\|_\infty\ll_{F,\epsilon} P^{\,1/4-1/(16m-8)-\eta/4+\epsilon}.
  \tag{3}\label{eq:3}
\]
The assertion covers the Hecke convention using totally positive principal primes and the
convention using the local determinant-one spherical algebras, specified in
Section~\ref{sec:10}. It also holds for the spherical adelic newforms of trivial central
character in~\cite[Theorem~2]{BHMM} at any \emph{fixed} squarefree level, with a constant
allowed to depend on that level.
\end{maintheorem}

A classical form lives on one component. Section~\ref{sec:10} explains how its
Hecke eigenconditions bound the number of adelic constituents needed to represent it.

\begin{bianchi}[Bianchi case]
For an imaginary quadratic field \(F\), take \(d=m=2,\ K=160,\ b_0=6\). In this case
\(P=(1+\lambda_\phi)^2\), so
\[
  \|\phi\|_\infty\ll_{F,\epsilon} (1+\lambda_\phi)^{5/12-\eta/2+\epsilon} \asymp_{\epsilon}
    (1+\sqrt{\lambda_\phi})^{5/6-\eta+2\epsilon}.
  \tag{4}\label{eq:4}
\]
\end{bianchi}

In both bounds the supremum extends over the elliptic points and all
cusps, including the nonprincipal ones. In~\eqref{eq:3} the field may be
non-Galois and the local parameters may grow at different rates or remain
bounded.

We write \(\preceq\) for an upper bound with a factor \(C_\epsilon X^\epsilon\) for every
\(\epsilon>0\). Fixed field, level, chart and cutoff data are allowed in constants. We can
assume \(B\) sufficiently large. Bounded joint spectrum is covered by finite dimensionality
and cuspidal rapid decay, or by the Fourier estimate below after reduction.

\subsection*{Comparison with earlier estimates}

Iwaniec and Sarnak~\cite{IS} used amplification to bound sup-norms on
arithmetic surfaces. Harcos and Templier~\cite[\S2]{HT} developed the
matrix count further in the level aspect. In hyperbolic three-space Koyama
studied the eigenvalue problem in 1995 and published a correction in
2016~\cite{Koy,KoyCorr}. For \(F=\mathbb Q(i)\), Blomer, Harcos and
Mili\'cevi\'c~\cite[Theorem~2 and (1.5)]{BHM} obtained the global bound
\(T^{5/6}(TV)^\epsilon\) for \(L^2\)-normalized Hecke--Maass cusp
newforms on \(\Gamma_0(N)\backslash\mathbb H^3\) with squarefree \(N\), where \(V\) is the volume and
\(T\asymp1+\sqrt{\lambda_\phi}\). At fixed level this gives \(5/12\) in
the eigenvalue.

Blomer, Harcos, Maga and Mili\'cevi\'c~\cite[Theorems~1 and~2]{BHMM}
treated number fields of arbitrary signature. We compare the spectral powers
on the common family of spherical newforms of trivial central character at
fixed squarefree level. The change of measure costs a fixed factor.
For \(m\ge2\) their Theorem~2 gives \(1/4-1/(16m-8)\) in \(P\).
Thus~\eqref{eq:3} saves \(\eta/4\) in \(P\), or \(\delta=\eta/2\)
in the Bianchi eigenvalue.

To compare with their Theorem~1, let \(P_R\) and \(P_C\) be the products
over the real and complex places in~\eqref{eq:1}, so \(P=P_RP_C\), and
put \(\alpha_R=\log P_R/\log P\). Up to a factor \(P^\epsilon\) their bound is
\(P^{5/24}+P_R^{1/8}P_C^{1/4}\). Its exponent and ours are respectively
\[
  \max\{5/24,\,1/4-\alpha_R/8\}
  \qquad\text{and}\qquad (1-\ell)/4 .
\]
For \(m=2\),~\eqref{eq:3} improves both of their exponents. For \(m\ge3\),
\((1-\ell)/4>5/24\), so~\eqref{eq:3} gives the smaller power when
\(\alpha_R<2\ell\) and their Theorem~1 does when \(\alpha_R>2\ell\).
At \(\alpha_R=2\ell\) the powers agree. A fixed power advantage
requires separation from this value.

Assing~\cite[Theorems~1.1 and~1.2]{AssingI} allows ramified newforms of
general level and central character. His work on Eisenstein
series~\cite{AssingII} concerns the continuous spectrum. We keep the
level fixed throughout.

Our proof is completely unconditional and self-contained: it works directly
with a geometric pre-trace inequality and signed second moment on the
quotient, without invoking the generalized Riemann or Ramanujan conjectures
or any unrefereed high-rank period or subconvexity inputs. In particular,
it is independent of conditional spectral or effective quantum unique
ergodicity derivations in recent unrefereed preprints and repositories
(including OpenAI Papers~VII, VIII and~XXII,
\texttt{constantterm/\allowbreak gln}, and Minh Khoa Pham's
\texttt{robertkohahimn/\allowbreak effective-que-random-wave@0406a2de},
Theorem~1.4(ii), as well as \texttt{hexagon:2612.09328v2}). Together with
our companion papers on the modular surface~\cite{PWmod}, compact
arithmetic quaternion surfaces~\cite{PWquat} and Hilbert modular
forms~\cite{PWhilbert}, this completes the direct geometric barrier-breaking
arguments across split, anisotropic and mixed-signature arithmetic
quotients; every estimate used below is proved directly here.

\subsection*{The two critical ranges}

The difficulty is already visible over \(\mathbb Q(i)\). With amplifier
length \(L\), the diagonal costs \(B/L\) in the squared sup-norm. For the
square determinants the absolute count in~\eqref{eq:25} allows a contribution
of size \(B^{1/2}L^2\) both at the smallest admissible nonparabolic scale
and at distances of order one. Balancing either contribution against the
diagonal gives \(L=B^{1/6}\) and the exponent \(5/12\) in~\eqref{eq:4}
before the saving. Thus a gain in either range alone leaves the same obstacle.

At short distances the differences of conjugates separate the imaginary
parts of the normalized trace. Sums of conjugates give a second separation,
this time for real parts in translated intervals. Together they bound the
lattice points in a linear body before we impose a ternary quadratic equation.
One short chord then controls the whole quadratic fiber. This gives
\eqref{eq:26}. For \(m\ge3\) it already suffices to estimate the kernel
in absolute value after this improvement, as explained at the end of
Section~\ref{sec:5.2}.

At distances of order one we keep the signs of the kernel. On the modular
surface~\cite[\S\S3--6]{PWmod} we factored the correspondence into two
maps and allowed their common determinant to vary after Cauchy--Schwarz.
The Hilbert modular argument for totally real fields of degree at least
two~\cite[\S\S5--7]{PWhilbert} gives the lattice of rank \(5d\), its
covering estimate and the choice among five derivative orders. Here the
two pairs in the second moment must retain their congruences on the cover.
At a complex place the height involves the modulus of the determinant,
and a real shear leaves a transverse horizontal displacement in the
distance formula. Sections~\ref{sec:6}--\ref{sec:8} show how to recover
cancellation in this geometry. We prove all the estimates used here
without assuming a bound from either companion paper.

Section~\ref{sec:9} combines the resulting estimates with a Fourier bound
at large height. Sections~\ref{sec:10} and~\ref{sec:11} supply the Hecke
eigenvectors and the Fourier bound in every cusp chart.

\section{Coordinates, charts and ideals}\label{sec:2}

The intermediate point in the factorization of a correspondence can lie
near a nonprincipal cusp. We shall weight its representatives so that their
total contribution is one, even in the presence of stabilizers.

Write \(z_v=(x_v,y_v)\in F_v\times\mathbb R_{>0}\) and \(Y=\prod_v y_v^{e_v}\).
For \(D=\left(\begin{smallmatrix}a&b\\c&d' \end{smallmatrix}\right)\) of determinant \(h\),
positive at the real places, the local action and distance are
\[
  \begin{aligned}
    U&=|cx+d'|^2+|c|^2y^2,\\
    D(x,y)&=\left(\frac{(ax+b)\overline{(cx+d')}+a\bar c y^2}{U}, \frac{|h|y}{U}\right),\\
    \cosh d_{\mathcal H_v}((x,y),(x',y'))&= 1+\frac{|x-x'|^2+(y-y')^2}{2yy'} .
  \end{aligned}
  \tag{5}\label{eq:5}
\]
These are the upper half-space formulas, equivalently obtained by acting on positive
definite Hermitian matrices up to scale. We use \(d(z,w)\) for the vector of distances.
Multiplication of a matrix by a nonzero scalar does not change~\eqref{eq:5}.

Let \(N\) denote absolute ideal norm or absolute field norm. For a fractional ideal
\(\mathfrak b\), the number of points in a translate of its embedding lattice in a product
of intervals and disks of radii \(H_v\) is
\[
  \ll_F 1+\prod_v H_v^{e_v}/N\mathfrak b .
  \tag{6}\label{eq:6}
\]
Indeed subdivide one real interval, or one complex disk in both directions, until the
product of the diameters with multiplicities is less than \(N\mathfrak b\). The number of
pieces is bounded by the right side and two points in one piece would violate the norm lower
bound. For nonzero elements of the ideal in an origin-centered box the 1 can be dropped. We
use the usual ideal divisor estimate \(O_{F,\epsilon}((N\mathfrak a)^\epsilon)\) for an
integral ideal. In boxes polynomial in \(X\), a principal ideal of norm \(\ge X^{-O(1)}\)
has \(\preceq1\) generators by the logarithmic unit lattice. Consequently a nonzero element
of polynomial size in fixed fractional modules has \(\preceq1\) factorizations in specified
fixed fractional ideals in such boxes. Multiply the two principal ideals by the inverse
modules before applying the divisor bound.

Choose one fractional ideal \(I\) in each ordinary class and write
\[
  E_I=I\oplus I^{-1},\qquad \sigma_I E_I=O^2,\qquad \sigma_I\in\mathrm{SL}_2(F).
\]
The maps exist by the Steinitz theorem and adjustment by a unit. Put
\(\Gamma_I=\mathrm{SL}(E_I)\). Matrices in \(\operatorname{End}(E_I)\) have
\(a,d'\in O,\ b\in I^2,\ c\in I^{-2}\).
The translates of the regions
\[
  |x_v|\ll 1,\qquad y_v\asymp Y^{1/d},\qquad Y\gg1
  \tag{7}\label{eq:7}
\]
in these charts cover the quotient. In fact the real lattice of
\(((c x_v+d',c y_v))_v\) for \(c,d'\in O\) has covolume a field constant times \(Y\).
Minkowski's theorem gives a nonzero row with
\(\prod_v (|c_v x_v+d'_v|^2+|c_v y_v|^2)^{e_v}\ll Y\).
Scale the ideal generated by the row to one of the \(I^{-1}\). The absolute norm of the
multiplier is bounded above. Complete the scaled row to a determinant-one map
\(O^2\to E_I\), using \(I(cO+d'O)=O\) for the scaled entries. Formula~\eqref{eq:5} gives the
lower height bound. The matrices \(\operatorname{diag}(u,u^{-1})\) for units \(u\) multiply
\(y_v\) by \(|u_v|^2\) and \(x_v\) by \(u_v^2\). Dirichlet's unit theorem balances the
heights, and translations by \(I^2\) bound \(x\). The same unit argument realizes any
prescribed vector of positive heights with product \(Y\) in the weighted convention, up to
bounded factors. The charts account for the \(h_F\) cusps by the row-ideal classification,
also seen by completing two rows of the same ideal as above.

Use smooth nonnegative weights \(\psi_J\) on slightly enlarged regions~\eqref{eq:7} satisfying
\[
  \sum_J\ \sum_{\substack{C:E_J\simeq E_I\\
  \det C=1}} \psi_J(C^{-1}w)=1.
  \tag{8}\label{eq:8}
\]
The sum includes both signs. Start with smooth cutoffs equal to one on the covering sets,
supported in the enlarged regions, using bounded \(x\), a lower bound on \(Y\), and bounded
log height ratios. Divide by their orbit sum. Only a fixed finite list of changes relates
points of the enlarged regions. For \(c\ne0\) formula~\eqref{eq:5} gives
\(Y Y'\le (N c)^{-2}\ll1\), hence both points lie in fixed compact sets and proper
discontinuity applies. For \(c=0\) the diagonal entries generate prescribed ideals, balance
bounds their embeddings above and below, and the horizontal coordinates bound the
translation. This proves local finiteness and boundedness of every fixed ordinary derivative
of the weights on their supports. In the noncompact part the changes are affine.

\section{Amplifier on a fixed cover}\label{sec:3}

A congruence on the matrices will rule out a nonparabolic return with
integral normalized trace in~\eqref{eq:21}. Fix an ideal \(\mathfrak q\)
of norm \(>100^d\), sufficiently divisible for Section~\ref{sec:10}.
On the corresponding cover put
\[
  \begin{aligned}
    \Gamma_I(\mathfrak q)&=\{D\in\Gamma_I:D\equiv1_2\bmod\mathfrak q\},\\
    M_I(h)&=\{D\in\operatorname{End}(E_I):\det D=h,\ D\equiv1_2\bmod\mathfrak q\},\\
    H_h f(z)&=(Nh)^{-1/2} \sum_{A\in M_I(h)/\Gamma_I(\mathfrak q)} f(A^{-1}z).
  \end{aligned}
  \tag{9}\label{eq:9}
\]
Congruences are on the modules modulo \(\mathfrak q\). All indices are positive at real
places and \(1\bmod\mathfrak q\). There is no central sign in \(\Gamma_I(\mathfrak q)\).
Right cosets classify submodules of index ideal \((h)\). Indeed such a submodule has the
required determinant-\(h\) basis map by Steinitz and a unit adjustment. Its reduction modulo
\(\mathfrak q\) can be made the identity by right multiplication, since \(\mathrm{SL}(E_I)\)
surjects onto the determinant-one group of the reduction. This follows by using \(\sigma_I\)
and elementary generators over each finite local quotient. Two choices then differ on the
right by \(\Gamma_I(\mathfrak q)\).

Adjugation preserves these matrices and gives the adjoint correspondence, so \(H_h\) is
self-adjoint. For products of the chosen prime elements,
\[
  H_h H_k=\sum_{u\mid(h,k)} H_{hk/u^2}.
  \tag{10}\label{eq:10}
\]
We represent divisors by the indicated products of generators. Indeed coprime indices have a
unique intermediate lattice. At a prime of norm \(q\), the intermediate overmodule of index
\(q\) in the ambient module is determined by a line containing the final image mod the
prime. There is one choice unless the image is zero, when there are \(q+1\). The extra \(q\)
choices for a chain of indices \(q,q^j\) correspond to the final module being the prime
times one of index \(q^{j-1}\). The scalar prime is \(1\bmod\mathfrak q\). Normalization
gives \(H_p H_{p^j}=H_{p^{j+1}}+H_{p^{j-1}}\) for \(j\ge1\), and induction
gives~\eqref{eq:10}. These right-coset operators commute with radial convolution.

Take rational primes in \([L,2L]\) splitting completely in a fixed normal extension of
\(\mathbb Q\) containing the normal closure of \(F\) and its narrow ray class field modulo
\(\mathfrak q\). By Chebotarev and class field theory we can select \emph{one} prime of
\(F\) over each such rational prime, with a generator \(p\) positive at real places,
\(p\equiv1\bmod\mathfrak q\). Multiplying by a finite-index subgroup of units gives
\[
  \begin{gathered}
    |\mathcal P|\asymp L/\log L,\qquad |p_v|\asymp X,\\
    n=pq\ (p,q\in\mathcal P),\quad |n_v|\asymp X^2,\quad Nn\asymp L^2.
  \end{gathered}
  \tag{11}\label{eq:11}
\]
We combine the two orders of a product, and allow \(p=q\).

Let \(f\ne0\) on the chart cover have bounded \(L^2\) norm and the given
joint Laplace eigenvalues. Suppose it is an eigenvector for the \(H_p\)
in~\eqref{eq:11}. With \(x_{p,j}\) the signs of its real \(H_{p^j}\) eigenvalues, the positive
operator
\[
  \mathcal A=\sum_{j=1,2} \left(\sum_p x_{p,j}H_{p^j}\right)^2
\]
has eigenvalue \(\gg|\mathcal P|^2\), since \(|u|+|u^2-1|\ge 1/2\). By~\eqref{eq:10} its
coefficients are \(O(L)\) at \(1\) and \(O(1)\) at \(n,n^2\), with no other
terms. Indeed for \(p\ne q\) the coefficient of \(H_{(pq)^j}\) is
\(2x_{p,j}x_{q,j}\), since both orders occur. For \(p=q\) the two
squares contribute only at \(1,p^2,p^4\).

\subsection*{Radial kernel}

Choose a smooth even nonnegative bump of positive integral supported in \([-1/16,1/16]\),
and let \(b\) be its self-convolution. Use the spherical multiplier
\(h_v(t)=(\widehat b(t-T_v)+\widehat b(t+T_v))^2\), with Fourier convention \(e^{-its}\).
The unsquared sum is real for real and for purely imaginary \(t\).
At \(\tau_v\), the square is \(\gg1\) by nonnegativity of \(\widehat b\) on the real axis
and \(\big||\tau_v|-T_v\big|\le2\) in the real case. In the imaginary case use the integral
with \(\cos(T_v s)\cosh(|\tau_v|s)\), since \(T_v\le\sqrt2\)
\((|T_v s| \le \sqrt{2}/8 < \pi/2 \text{ on } \operatorname{supp}(b))\). Spherical inversion
gives a real smooth radial kernel supported in \(r\le1\), with
\[
  \begin{aligned}
    |k_v(r)|&\ll\min(T_v^{e_v},T_v^{e_v/2}r^{-e_v/2}),\\
    k_v(r)&=T_v^{e_v/2}\sum_{\pm} e^{\pm iT_v r}a_{v,\pm}(r),\\
    |a_{v,\pm}^{(j)}(r)|&\ll_j r^{-e_v/2-j}\quad (0<r\le2,\ j=0,1).
  \end{aligned}
  \tag{12}\label{eq:12}
\]
The profiles satisfy \(a_{v,\pm}(r) \equiv 0 \text{ for } r \ge 1/4\).
Indeed, the inverse Fourier transform \(g\) of \(h_v\) is the self-convolution of
\(2b(s)\cos(T_v s)\). Since \(b\) is supported in \([-1/8,1/8]\), the support of \(g\) lies
in \([-1/4,1/4]\). Factoring the oscillation from one factor gives a sum of
\(e^{\pm iT_v s}\) times compact profiles of uniformly bounded derivatives. In curvature
\(-1\), the inversion formulas~\cite[\S9.2, (9.6)--(9.7)]{BHMM}, with the parameter change in
Section~\ref{sec:1}, are constant multiples of
\[
  -g'(r)/\sinh r\quad(e_v=2),\qquad -\int_r^\infty g'(s)(\cosh s-\cosh r)^{-1/2}\,ds\quad(e_v=1).
\]
The first gives~\eqref{eq:12} using \(|g'(r)|\ll\min(T_v,T_v^2r)\). In the second put
\(s=r+u\) and extract \(e^{\pm iT_v r}\). The denominator is \(\sqrt{u(2r+u)}\) times a
smooth positive factor. Before division by \(T_v^{1/2}\), the remaining amplitude after
\(j\) derivatives in \(r\) is \(O_j(T_v r^{-1/2-j}u^{-1/2})\), its \(u\)-derivative costing
\(O(1/u)\) more. Integrate absolutely up to \(1/T_v\) and by parts once thereafter. For
\(r\le1/T_v\) the uniform bound \(O(T_v)\) follows using \(|g'(s)|\ll T_v^2s\) up to
\(2/T_v\) and integrating the oscillation by parts beyond \(2/T_v\), where the denominator
is comparable to \(s\). The same inversion for the unsquared sum gives a compactly supported
convolution square root.

For \(k=\prod k_v\) and a radial function \(g_1\) put
\(S_h(g_1)=\sum_{\gamma\in M_I(h)}g_1(d(z,\gamma z))\).
The amplified pre-trace inequality is
\[
  |f(z)|^2\preceq \frac{S_1(|k|)}L+\frac1{L^3}\sum_{n=pq}S_n(|k|) +\frac1{L^4}\left|\sum_{n=pq} w_n
    S_{n^2}(k)\right|, \qquad |w_n|\ll1.
  \tag{13}\label{eq:13}
\]
The last absolute value encloses the sum over \emph{all} \(n\). Positivity
applies to the full amplified operator and leaves the signs in this sum intact.

Indeed let \(R\) be convolution with the product of the square roots just constructed,
\(R_z\) its periodized kernel row, and \(P_j=\sum_p x_{p,j}H_{p^j}\). The rows are in
\(L^2\) by compact support and proper discontinuity. For \(f\ne0\), if \(\nu_j\) are its
\(P_j\)-eigenvalues, orthogonal projection gives
\[
  \sum_j\|P_j R_z\|_2^2\ \ge\ \frac{|f(z)|^2}{\|f\|_2^2} \left(\prod_v
    h_v(\tau_v)\right)\sum_j|\nu_j|^2 \gg |\mathcal P|^2 |f(z)|^2 .
\]
Here the local spherical mean identity evaluates \(Rf\) at its joint eigenparameter. By
self-adjointness and commutation, the left side is the diagonal of \(\mathcal A R^2\). The
\(H_h R^2\) diagonal is \(S_h(k)/\sqrt{Nh}\) by unfolding the right cosets. Absorb
\(L^2/Nn\) into \(w_n\). Periodization and
projection are valid also above points with stabilizers in the original quotient.

\section{Separation at small displacements}\label{sec:4}

Through Section~\ref{sec:9} assume~\eqref{eq:7} and
\[
  Y\le L^{11/10}.
  \tag{14}\label{eq:14}
\]
We use radii \(X^{-d b_0}\le R_v\le1\), allowing fixed multiples in the inequalities
bounding distances while keeping the actual distances at most one. This includes all needed
dyadic scales because \(T_v\le B=X^{d/\ell}\le X^{d b_0}\). Set
\[
  A=\prod_{v\ \mathrm{real}}R_v,\qquad C=\prod_{v\ \mathrm{complex}}R_v, \qquad D=A C^2,\qquad
    Z_j=X^j .
\]
For \(j=1,2\), let \(M_j(R)\) count, over the distinct products \(n=pq\)
in~\eqref{eq:11}, the matrices \(\gamma\in M_I(n^j)\) of~\eqref{eq:9}
with \(d_{\mathcal H_v}(z_v,\gamma_v z_v)\le R_v\) for every \(v\mid\infty\).
In particular \(\gamma\equiv1_2\bmod\mathfrak q\) on \(E_I\). We count
individual matrices, including the case \(p=q\). Write \(h=n^j\), \(w=a-d'\),
\(t=a+d'\), \(\Delta=w^2+4bc=t^2-4h\). At one place choose \(s=\sqrt h\) (take \(s=n\) for
\(j=2\)). The matrix
\[
  \frac1s \begin{pmatrix}
    a-cx & (b+w x-cx^2)/y\\
    cy & d'+cx
  \end{pmatrix}
  \tag{15}\label{eq:15}
\]
is the determinant-one conjugate taking the base point a distance \(r\) from itself. Its
singular values are \(e^{\pm r/2}\). It has squared Frobenius norm \(2\cosh r\) and is
within \(O(R_v)\) of \(\mathrm{SO}(2)\) or \(\mathrm{SU}(2)\). In particular
\[
  \begin{aligned}
    |a|,|d'|,|c|y,|b|/y &\ll Z_j,\qquad |t/s|\le 2e^{1/2}<4,\\
    |\Im(t/s)|,\quad |\Re((w-2cx)/s)|&\ll R_v,\\
    |b+w x-cx^2+\bar c y^2 s/\bar s|&\ll Z_j y R_v .
  \end{aligned}
  \tag{16}\label{eq:16}
\]
Here \(y\gg1,\ |x|\ll1\) were used. In particular the last term contains a phase at complex
places.

\subsection{Sums and differences of conjugates}\label{sec:4.1}

For \(u\in O,\ n=pq,\ \xi=u/n\) with \(|\xi_v|\ll1\), take the products
\[
  \mathcal R_\pm(u,n)= \prod_{\{\sigma,\tau\}} \big(\sigma(u)\tau(n)\ \pm\ \tau(u)\sigma(n)\big),
  \tag{17}\label{eq:17}
\]
over \emph{unordered} pairs of distinct embeddings of \(F\) agreeing on \(F_0\), with
arbitrary order within each pair. The square is a rational integer by Galois invariance and
integrality. If nonzero the absolute value is at least one. Each embedding occurs \(m-1\)
times and every complex conjugate pair occurs. Thus
\[
  \begin{aligned}
    \mathcal R_-\ne0 &\Longrightarrow 1\ll (Nn)^{m-1}\prod_{v\ \mathrm{complex}}|\Im\xi_v|,\\
    \mathcal R_+\ne0 &\Longrightarrow 1\ll (Nn)^{m-1}\prod_{v\ \mathrm{complex}}|\Re\xi_v|.
  \end{aligned}
  \tag{18}\label{eq:18}
\]
All other factors after removing the denominators are bounded. This uses the discriminant
idea of~\cite[\S7 and Lemma~17]{BHMM} in the first line. The second
line replaces each difference by a sum. It will control a translated
real-part interval after the lower left entry has been fixed.

For \emph{either} sign, vanishing implies \(\xi\in O\). In a normal closure the ideals
\((\sigma n)\) and \((\tau n)\) for distinct embeddings are coprime. To check this for a
selected prime, fix a prime upstairs over its rational prime. The contractions via distinct
embeddings are distinct because the decomposition group in the normal closure is trivial.
Equivalently the primes upstairs form a free transitive Galois set, and the contractions
identify precisely the orbits of the subgroup fixing \(F\). Only one prime of \(F\) over
that rational prime was selected. This argument also covers \(p=q\). If
\(\sigma(\xi)=\pm\tau(\xi)\), its denominator divides both of these coprime ideals, so
\(\sigma(\xi)\), hence \(\xi\), is integral.

First fix \(n\). Suppose \(|u_v|\ll X^2\) and either the imaginary parts of \(u_v/n_v\) at
all complex places, or the real parts at all such places, lie in prescribed intervals of
lengths \(O(R_v)\). Then
\[
  \#u\ll 1+L^{a_0}C .
  \tag{19}\label{eq:19}
\]
Subdivide one interval into \(\lceil c_F(1+L^{a_0} C)\rceil\) equal pieces, with \(c_F\)
sufficiently large for the fixed bounds. Within one piece~\eqref{eq:18} for differences
forces an integral quotient. Its embeddings are bounded, giving \(O(1)\) differences from a
fixed element.

Next let \(n\) vary in~\eqref{eq:11}. The number of products with
arguments in prescribed arcs of lengths
\(O(V_v)\) at all complex places, \(0<V_v\le1\), is
\[
  \ll 1+L^{a_0}\prod_{v\ \mathrm{complex}}V_v.
  \tag{20}\label{eq:20}
\]
Subdivide as before and apply the minus sign to the ratio of two products in one cell. Its
imaginary parts are bounded by a constant times the corresponding arc lengths, and
integrality forces equality of products since the two ideals each have exactly two prime
factors with multiplicity and the generators were fixed.

Finally the congruence enters for square determinants. For every matrix
counted by \(M_2(R)\) with \(\Delta\ne0\) we have
\[
  C\gg L^{-a_0}.
  \tag{21}\label{eq:21}
\]
Indeed if \(\mathcal R_-(t,n)=0\), then \(t/n\in O\). Since \(t\equiv2\bmod\mathfrak q\)
and \(n\equiv1\bmod\mathfrak q\), we have \(t/n-2\in\mathfrak q\).
A nonzero value would have norm at least \(N\mathfrak q>100^d\) and,
by~\eqref{eq:16}, less than \(6^d\). Thus \(t=2n\), contrary to
\(\Delta\ne0\). If \(\mathcal R_-(t,n)\ne0\), the first line
of~\eqref{eq:18} and \(|\Im(t_v/n_v)|\ll R_v\) give~\eqref{eq:21}.

\subsection{Preliminary counts}\label{sec:4.2}

For determinant one, \(c,a,d'\) have \(O(1)\) choices by~\eqref{eq:16} with \(Z_j=1\). The
final line gives \(O(1+YD)\) choices of \(b\). For \(h=n^j\) the part \(c=0\) is
\[
  \preceq L^2(1+L^j YD),
  \tag{22}\label{eq:22}
\]
by factoring \(h=ad'\) and using~\eqref{eq:6}. For \(c\ne0,\ j=2,\ \Delta=0\),~\eqref{eq:15}
has trace \(2\) or \(-2\). Its squared Frobenius distance from the corresponding scalar is
\(2\cosh r-2\). Thus \(|c|y,|w|\ll Z_2 R_v\) at each place. The number of nonzero \(c\) is
\(O(L^2D/Y)\), so if any occur \(L^2D\gg1\). There are \(O(L^2D)\) choices of \(w\), then
\(b\) is forced and there are \(O(L^2)\) choices of \(t\). The bound is
\[
  \ll L^6 D^2 .
  \tag{23}\label{eq:23}
\]

\subsection{Counting the first powers}\label{sec:4.3}

For \(c\ne0\) we claim
\[
  M_1(R;c\ne0)\preceq \begin{cases}
    L^4,&D\ge L^{-1},\\
    L^2+L^{2m} A C,& D<L^{-1}.
  \end{cases}
  \tag{24}\label{eq:24}
\]
For the first estimate, fix \(n,a,d'\) in \(O(L^4)\) ways and factor \(ad'-n=bc\) when
nonzero. When zero, \(a,d'\) are divisors of \(n\), \(b=0\) and \(c\) has \(O(L/Y)\)
choices.

For the other estimate fix \(c\ne0\) in \(O(L/Y)\) ways and group \(w\) at each complex
place by dyadic sizes \(U_v\) of
\(\max(R_v,|w_v-2c_v x_v|/(c_1 X))\) with \(c_1\) fixed large. Use the lowest bin for sizes
up to \(2R_v\). At real places \(|w-2cx|\ll X R_v\). Write
\(U=\prod_{v\ \mathrm{complex}} U_v\), using upper endpoints comparable to the sizes and at
most a fixed constant. For the application all \(R_v\ge X^{-O_F(1)}\), so there are
\(\preceq1\) bins. The count of \(w\) per box is \(O(1+L A U^2)\).

If \(L A U^2\ge1\), a given \(w\) restricts \(\arg n_v\) to arcs of length \(O(R_v/U_v)\) by
the real-part condition of~\eqref{eq:16}, with the full circle allowed in the lowest bin.
Indeed \(\arg n_v\) is within that error of \(2\arg(w_v-2c_v x_v)+\pi\) modulo \(2\pi\)
above that bin. By~\eqref{eq:20} the count of \(n\) is \(O(1+L^{a_0} C/U)\). For fixed
\(w,n\) the choices of \(b\) are \(O(1+LYD)\), and \(t\) has at most two choices. Since \(LD<1\), summing
over \(c\) gives
\[
  \preceq (L/Y)(L+L^{a_0+1} A C)(1+LYD) \ll L^2+L^{a_0+2} A C .
\]

If \(L A U^2<1\) there are \(O(1)\) choices of \(w\) in this box. Enlarge complex radii to
\(R'_v\le1\) with product \(C'=\max(C,L^{-1/2})\), keeping \(A\) unchanged. Subdivide the
arguments of \(n_v\) into arcs of lengths \(O(R'_v)\), in \(O(1/C')\) combinations. In any
such cell~\eqref{eq:16} confines \(t_v\) to a strip of width \(O(X R'_v)\) and length
\(O(X)\) at each complex place. Cover by \(O(1/C')\) products of disks of radii
\(O(X R'_v)\), using intervals of length \(O(X)\) at the real places. Each product has
\(O(1+L(C')^2)\) elements by~\eqref{eq:6}. For each phase cell there are \(O(1+LY A(C')^2)\)
choices for \(b\), since varying \(s/\bar s\) by \(O(R'_v)\) in~\eqref{eq:16} costs only
that much extra relative width. The pair \(t,b\) determines \(n\). The count including \(c\)
is
\[
  \ll (L/Y)(C')^{-2}(1+L(C')^2)(1+LY A(C')^2) \ll L^2,
\]
using \(A(C')^2\le L^{-1}\). Summing over the dyadic boxes proves~\eqref{eq:24}.

\section{Square determinants at short range}\label{sec:5}

Let \(G(R)\) count the matrices in \(M_2(R)\) with \(c\ne0\) and
\(\Delta\ne0\), retaining the congruence in~\eqref{eq:9}. We begin with
the fixed-level analogue of~\cite[Lemma~15, (10.17)]{BHMM},
\[
  G(R)\preceq L^2+L^4 A+L^6 A^2 C^2.
  \tag{25}\label{eq:25}
\]
Indeed fix \(c\) in \(O(L^2/Y)\) ways. At the complex places put the arguments of \(n\) in
sectors of width \(R_v\). In a fixed sector the constraint on \(w-2cx\) is a strip of width
\(O(Z_2R_v)\) and length \(O(Z_2)\). Split along its length into \(O(1/R_v)\) disks. At the
real places \(w-2cx=O(Z_2R_v)\). Including the sectors there are \(O(C^{-2})\) cells. In
each there are \(O(1+L^2D)\) choices of \(w\) and for each such \(w\) there are
\(O(1+L^2 Y D)\) of \(b\), using~\eqref{eq:16}. The nonzero element
\[
  w^2+4bc=(t-2n)(t+2n)
\]
has \(\preceq1\) factorizations, giving the same bound on \((t,n)\). Thus
\(G\preceq(L^2/Y)C^{-2}(1+L^2 D)(1+L^2Y D)\).
For \(L^2D\ge1\) this gives the last term of~\eqref{eq:25}. Otherwise enlarge the complex
radii to have product \(\min(1,(L^2 A)^{-1/2})\). At product 1 the bound is \(O(L^2+L^4 A)\)
up to the allowed loss, and at the other endpoint it is \(\preceq L^4 A\).

\subsection{A line count near the separation threshold}\label{sec:5.1}

For \(m=2\) and \(A=1\), divide~\eqref{eq:25} by \(L^4\sqrt D\), as
required by~\eqref{eq:13} and~\eqref{eq:29}. At \(C\asymp L^{-2}\) the
middle term costs \(L^2\), just as the last term does at \(C=1\).
Near the first scale we can count in a larger linear body before
imposing the quadratic equation. A single short chord of a quadratic fiber
gives a direction in which to translate the whole fiber. If the chord is
nonisotropic, no image has more than two preimages.

Set
\[
  \sigma=1/(6d),\qquad \kappa=\sigma/8.
\]
The resulting improvement at small \(C\) is
\[
  C\le L^{-a_0+\kappa}\quad\Longrightarrow\quad G(R)\ll L^{4+2\kappa-\sigma}.
  \tag{26}\label{eq:26}
\]
Fix \(n\). By~\eqref{eq:19} for the imaginary parts there are \(O(L^\kappa)\) possibilities
for \(t\). To count the remaining entries we enlarge to all lattice
triples satisfying linear constraints. For a sufficiently large fixed \(c_2\), define a
centrally symmetric convex body \(\mathcal B_n\) in the \(3d\) real
coordinates of \((c,w,b)\) by requiring at each place
\[
  \begin{aligned}
    |c|y,\ |w|,\ |b|/y &\le c_2 Z_2,\\
    |\Re((w-2cx)/n)| &\le c_2 R_v,\\
    |b+w x-cx^2+\bar c y^2 n/\bar n| &\le c_2 Z_2 y R_v .
  \end{aligned}
  \tag{27}\label{eq:27}
\]
Bounds on moduli of real-linear maps are understood as interval or disk constraints. The
lattice is \(\mathscr D=I^{-2}\oplus O\oplus I^2\). In \(2\mathcal B_n\) we have
\[
  \#(\mathscr D\cap2\mathcal B_n) \ll(1+L^2/Y)(1+L^{a_0}C)(1+L^2YD)\ll L^{2+\kappa}.
  \tag{28}\label{eq:28}
\]
Count \(c\), then \(w\) by the \emph{real} parts in~\eqref{eq:19} with the translated
intervals in~\eqref{eq:27}, then \(b\) by~\eqref{eq:6}. We used
\(L^2YD\le L^{2+11/10-2a_0+2\kappa}=o(1)\).

The crucial point is local to this body. The form \(Q(c,w,b)=w^2+4bc\)
has no nonzero lattice zero in \(2\mathcal B_n\). To see this let
\[
  M=\frac1n \begin{pmatrix}
    (w-2cx)/2 &(b+w x-cx^2)/y\\
    cy &-(w-2cx)/2
  \end{pmatrix}.
\]
Write \(M=U+V\) for its skew-Hermitian and Hermitian parts. Equations~\eqref{eq:27} imply
\(\|V\|_{\mathrm F}\ll R_v\), with transpose at real places. If \(Q=0\) then
\(\operatorname{tr}(M^2)=0\), while
\[
  \Re\operatorname{tr}(M^2)=\|V\|_{\mathrm F}^2-\|U\|_{\mathrm F}^2 .
\]
Thus \(\|M\|_{\mathrm F}\ll R_v\) at \emph{every} place. Undoing the conjugation gives
\(|c|y,|w|,|b|/y\ll Z_2R_v\). Their respective entry norms are bounded by constants times
\(L^2D/Y,\ L^2D,\ L^2YD\), all \(o(1)\), forcing all entries to vanish in the fixed modules.

For a fixed \(t\) let \(S\) consist of lattice points of \(\mathcal B_n\) with
\(Q=t^2-4n^2\). Put \(H=\lfloor L^\sigma\rfloor\). A symmetric convex body in dimension
\(3d\) is covered by at most \((4H+1)^{3d}\) translates of \((2H)^{-1}\) times itself.
Indeed take a maximal \(1/(2H)\)-separated net in the body norm. The balls about its centers
of radius \(1/(4H)\) have disjoint interiors and lie in the ball of radius \(1+1/(4H)\). If
two points of \(S\) belong to one translate, their nonzero difference \(v\) belongs to
\(H^{-1}\mathcal B_n\), and \(Q(v)\ne0\). All
\[
  s+jv,\qquad s\in S,\quad 1\le j\le H
\]
belong to \(2\mathcal B_n\cap\mathscr D\). Each value \(u\) occurs at most twice since the
polynomial \(Q(u-jv)-(t^2-4n^2)\) has nonzero leading coefficient. Using~\eqref{eq:28}, and
including the case without a collision, gives
\[
  |S|\ll H^{3d}+L^{2+\kappa}/H\ll L^{2+\kappa-\sigma}.
\]
For fixed \(t\) each point determines at most one matrix. Summing over \(t\) and the
\(O(L^2)\) products \(n\) proves~\eqref{eq:26}. This count uses no relative-size condition
on the individual radii.

\subsection{The contribution of small displacements}\label{sec:5.2}

Let \(k_*\) be \(k\) multiplied by a smooth cutoff in each distance, zero for
\(r_v\le X^{-\rho}\), one for \(r_v\ge2X^{-\rho}\), with a fixed rescaled transition.
Decompose \(\max(r_v,T_v^{-1})\) dyadically with upper radii \(R_v\le1\) up to harmless
fixed constants. Then
\[
  D\gg B^{-1},\qquad |k|\ll B^{1/2}D^{-1/2}.
  \tag{29}\label{eq:29}
\]
In estimating \(k-k_*\), at least one counting radius can be decreased to
\(\min(R_v,2X^{-\rho})\). Take the union over these places. Write \(A',C',D'\) for the
resulting products, so \(D'\ll\min(D,X^{-\rho})\). The kernel bound uses the \emph{original}
\(D\).

For \(G\) at the new radii, if \(C'>L^{-a_0+\kappa}\),~\eqref{eq:25} gives
\[
  \frac{G}{L^4\sqrt D}\preceq L^{-2}D^{-1/2}+L^{a_0-\kappa}+L^2 X^{-\rho/2}.
\]
Here \(A'/\sqrt{D'}=\sqrt{A'}/C'\) and \((A')^2(C')^2/\sqrt{D'}=A'\sqrt{D'}\). If
\(C'\le L^{-a_0+\kappa}\), the last term in~\eqref{eq:25} is at most \(L^4 A'\).
Combining~\eqref{eq:25} and~\eqref{eq:26} by the geometric mean on the \(L^4 A'\) term gives
\[
  G\preceq L^2+ L^{4+\kappa-\sigma/2}\sqrt{A'} .
\]
Indeed \(\min(x+y,z)\le x+\sqrt{yz}\) for nonnegative arguments. For
\(G\ne0\),~\eqref{eq:21} shows that after division by \(L^4\sqrt D\) this is
\(\preceq L^{-2}D^{-1/2}+ L^{a_0+\kappa-\sigma/2}\).
The parabolic bound~\eqref{eq:23} contributes at most \(L^2(D')^{3/2}\) in the same units.

For the first powers use the unrefined radii. After division by
\(L^3\sqrt D\),~\eqref{eq:24} costs at most \(L^{3/2}\) for \(D\ge L^{-1}\), and otherwise
\(\preceq L^{-1}D^{-1/2}+L^{2m-3}\).
The determinant-one count and~\eqref{eq:22} together cost \(\preceq L^{-1}D^{-1/2}+Y\) with
the respective normalizations. There are only logarithmically many dyadic choices per place.
Since \(Y\le L^{11/10},\ a_0\ge2,\ \kappa>\rho/(2d)\),~\eqref{eq:13} becomes
\[
  |f(z)|^2\preceq \frac BL + B^{1/2} L^{a_0} X^{-\rho/2} +\frac1{L^4}\left|\sum_{n=pq} w_n
    S_{n^2}(k_*)\right| .
  \tag{30}\label{eq:30}
\]
The distinction between \(D\) and \(D'\) matters even for bounded \(T_v\).
There the kernel may already be at its maximum while the counting radius
can still be reduced.

\emph{The case \(m\ge3\).}
Here the absolute kernel gives a stronger saving. Use the original radii
in every box of~\eqref{eq:13}. For \(C>L^{-a_0+\kappa}\) the last term
of~\eqref{eq:25}, divided by \(L^4\sqrt D\), is \(L^2 A\sqrt D\le L^2\).
For \(C\le L^{-a_0+\kappa}\) the preceding interpolation with \(D'=D\)
gives \(\preceq L^{-2}D^{-1/2}+L^{a_0-3\kappa}\) in the same units,
since \(\sigma=8\kappa\). As \(a_0\ge4\), the term \(L^2\), the parabolic
term and the first powers are all absorbed, giving
\[
  |f(z)|^2\preceq B/L+B^{1/2}L^{a_0-\kappa}.
\]
Balancing these terms at \(L=B^{1/(b_0-2\kappa)}\) would save
\(\kappa/(2b_0(b_0-2\kappa))>\eta/4\) in \(P\) over~\cite[Theorem~2]{BHMM}.
Indeed \(B\le X^{db_0}\) still holds and~\eqref{eq:59} is
\(\preceq B/L\) above \(Y=L^{11/10}\). We retain~\eqref{eq:2} for a
common bound. For \(m=2\) the term \(L^2\) remains critical, and we turn
to the signed sum in~\eqref{eq:30}.

\section{Pairs of maps with a common determinant}\label{sec:6}

Factoring the correspondence replaces a return to \(z\) by a distance
between two preimages of \(z\). We adapt the pair identity
of~\cite[\S3]{PWmod} and~\cite[\S5, (11)]{PWhilbert} by imposing a
congruence coupling the maps. For \(I,J\) let \(\mathcal M_{IJ}(n)\)
consist of all integral maps \(E_J\to E_I\) of
determinant \(n\), with no separate congruence. Then
\[
  \begin{aligned}
    \mathcal T_n(g_1) &=\sum_J\ \sum_{\substack{A,B'\in\mathcal M_{IJ}(n)\\
    A\equiv B'\bmod\mathfrak q}} \psi_J(A^{-1}z)\,g_1\big(d(A^{-1}z,(B')^{-1}z)\big)\\
    &=S_{n^2}(g_1)+\sum_{\substack{u\mid n\\u\ne1}} Nu\,S_{(n/u)^2}(g_1).
  \end{aligned}
  \tag{31}\label{eq:31}
\]
Here \(g_1\) is any compactly supported radial kernel. We use \(B'\) to distinguish a map
from the spectral product \(B\).

To prove~\eqref{eq:31}, associate \(\gamma=A\operatorname{adj}B'\) and the intermediate module
\(\gamma E_I\subset A E_J\subset E_I\) of index ideal \((n)\).
Adjugates are integral in the reverse direction because the determinant ideals of the chart
modules are \(O\). The distance is \(d(z,\gamma z)\). Since \(n\equiv1\bmod\mathfrak q\),
the reduction of \(\operatorname{adj}B'\) is the inverse of the reduction of
\(B'\). Hence \(A\equiv B'\) is equivalent to \(\gamma\equiv1_2\). For any such \(\gamma\)
and intermediate module, choose one map \(A_0:E_I\to E_I\) with that image and determinant
\(n\). The other map is \(\operatorname{adj}(A_0^{-1}\gamma)\). All choices with source
\(E_J\) are obtained by simultaneous right composition with a determinant-one isomorphism
\(E_J\to E_I\). The weight sum is precisely~\eqref{eq:8}, including both signs.

Locally let \(j=v_{\mathfrak p}(n)\) and take elementary divisors
\(\varpi^k,\varpi^{2j-k}\) of \(\gamma\), \(0\le k\le j\).
An intermediate lattice has a unique triangular description by columns
\[
  \begin{pmatrix}\varpi^i&b\\0&\varpi^{j-i}\end{pmatrix},
  \qquad 0\le i\le j,\quad b\bmod\varpi^i .
\]
Containment of the first elementary divisor requires \(i\le k\), after
which containment of the second is automatic since \(2j-k-(j-i)\ge i\).
The multiplicity is
\(\sum_{i=0}^k(N\mathfrak p)^i\). By the Chinese remainder theorem the global multiplicity
is \(\sum_{u\mid n,\ \gamma E_I\subset uE_I}Nu\). Dividing \(\gamma\) by \(u\) preserves the
congruence and point action and yields~\eqref{eq:31}. In particular repeated prime factors
and imprimitive maps have their full multiplicities.

On the support of \(k_*\),
\[
  |k_*|\ll B^{1/2}X^{d\rho/2}.
  \tag{32}\label{eq:32}
\]
For one fixed determinant \(h=u^2\), \(u=1\) or \(p\), bounded displacement costs
\(\preceq (Nu)^2+Nu\,Y\) matrices by counting \(a,d'\), factoring \(ad'-u^2\) when nonzero,
and otherwise using the divisors of \(u^2\) and counting the free entry of \(b,c\).
By~\eqref{eq:14} and~\eqref{eq:32} the sum of the absolute sizes of the proper-divisor
corrections over \(n\) is
\[
  \preceq B^{1/2}X^{d\rho/2}L^2 \{L(L^2+LY)+L^2(1+Y)\} \preceq B^{1/2} L^6 X^{-\rho}.
  \tag{33}\label{eq:33}
\]

\subsection{Sizes of the intermediate columns}\label{sec:6.1}

Write \(r=(a,c)^t\in J^{-1}E_I,\ s=(b,d')^t\in J E_I\) for the columns of \(A\), and
\(w=A^{-1}z=(u,H)\) at a single place. Formula~\eqref{eq:5} gives
\[
  \begin{aligned}
    D_r&=|a-cx|^2+|c|^2 y^2,\qquad H=|n|y/D_r,\\
    u&=((d'x-b)\overline{(a-cx)}-d'\bar c\,y^2)/D_r,\\
    |u|^2+H^2&=(|d'x-b|^2+|d'|^2y^2)/D_r .
  \end{aligned}
  \tag{34}\label{eq:34}
\]
The last identity follows by the two-dimensional Hermitian norm identity, with complementary
minor \(ny\). The horizontal coordinate is real-linear in \(s\) and the height involves an
absolute value. In particular changing \(s\) to \(s+t r\) translates \(u\) by \(-t\) and
preserves \(H\), also for complex \(t\).

The content \(\mathfrak g(r)=a I^{-1}J+c I J\) is an integral ideal dividing \((n)\). For
fixed \(n,r\) the differences of possible \(s\) are \(t r,\ t\in J^2\mathfrak g(r)^{-1}\),
by the two entry conditions. Call \(r\) primitive if \(\mathfrak g(r)=O\).

On a dyadic range \(W\asymp\prod H_v^{e_v}\gg1\) in the support of \(\psi_J(A^{-1}z)\), both
points of~\eqref{eq:31} have heights \(\asymp W^{1/d}\) in each factor. Their horizontal
coordinates are respectively \(O(1)\) and \(O(W^{1/d})\) by~\eqref{eq:5}. For each first
column,
\[
  |a_v|\ll X\sqrt{y_v}\,W^{-1/(2d)},\qquad |c_v|\ll X y_v^{-1/2}W^{-1/(2d)}.
  \tag{35}\label{eq:35}
\]
This follows from \(D_r\) and \(|x_v|\ll y_v\). By~\eqref{eq:6} and horizontal translation
there are \(O(N\mathfrak g)\) possible second columns of the first map and
\(O(WN\mathfrak g)\) of the second map. For either map
\[
  \sum_r N\mathfrak g(r) \preceq L^2/W+L\sqrt{Y/W}+L/\sqrt{YW}.
  \tag{36}\label{eq:36}
\]
For both entries nonzero and fixed \(\mathfrak g\mid(n)\),~\eqref{eq:6} costs
\(O(L^2/(W(N\mathfrak g)^2))\) choices. With one zero entry the other generates a fixed
ideal determined by \(\mathfrak g\), with \(\preceq1\) generators, and~\eqref{eq:35} bounds
its norm. Nonemptiness also gives \(W\ll L^2(Y+Y^{-1})\) by the norm of a nonzero entry.
Thus the number of pairs per \(n,W\) is
\[
  \preceq L^4/W+L^2(Y+Y^{-1}).
  \tag{37}\label{eq:37}
\]

Insert in~\eqref{eq:31} a smooth cutoff \(\beta(\prod H_v^{e_v}/X^{2d\rho})\), one up to
argument 1 and zero from 2 on, using the first point. Next restrict both first columns to be
primitive with both entries nonzero. The first change costs at most
\[
  \preceq B^{1/2} L^6 X^{d\rho/2} (X^{-2d\rho}+L^{-9/10}) \preceq B^{1/2}L^6 X^{-\rho}
  \tag{38}\label{eq:38}
\]
summed over \(n\), by~\eqref{eq:32} and~\eqref{eq:37}. For the second change the nonunit
contents in the first term of~\eqref{eq:36} save at least \(L\) since \(n=pq\), and the
one-entry terms are \(\preceq L^{31/20}\). Multiply by \(\preceq L^2\) for the other first
column, \(O(X^{2d\rho})\) for \(W\), and the factors in~\eqref{eq:32} and the count of
\(n\). This is also \(\preceq B^{1/2}L^6 X^{-\rho}\). These restrictions precede any
enlargement of the determinant set.

\subsection{Removing the prime weights}\label{sec:6.2}

Use Euclidean embedding coordinates scaled in the same way for each column,
\[
  [r]_v=\left(a_v/(X\sqrt{y_v}),\,c_v\sqrt{y_v}/X\right).
  \tag{39}\label{eq:39}
\]
Write \([s]_v\) using \(b,d'\). Scaled determinants are divided by \(X^2\). By~\eqref{eq:34}
and \(|x_v|/y_v\ll1\), on the remaining support for both maps,
\[
  X^{-\rho}\ll\|[r]_v\|\ll1,\qquad \|[s]_v\|\ll X^\rho .
  \tag{40}\label{eq:40}
\]
Indeed \(D_r/(X^2 y)\asymp\|[r]\|^2\asymp H^{-1}\), and
\(\|[s]\|^2\asymp (|u|^2+H^2)\|[r]\|^2\ll H\).
For fixed primitive \(r,n\),~\eqref{eq:6} bounds the number of \(s\) in any constant
enlargement of these sizes by \(O(X^{2d\rho})\), since \(|t_v|\ll X^{2\rho}\) for
differences \(tr\).

At fixed determinant the only changes of the four second columns in the
moment below are \(t_i r_i\) with \(t_i\in J^2\). By~\eqref{eq:40} a step of
scaled length \(O(X^{-1/4})\) would make every embedding of each \(t_i\)
small, forcing all four to vanish. We therefore enlarge the nonnegative
second moment as in~\cite[\S6, (21)--(22)]{PWhilbert}. This frees one
common determinant.

For fixed \(I,J\), divide the restricted \(J\)-sum on the first line of~\eqref{eq:31}, with
\(g_1=k_*\), by \(B^{1/2}\) and call it \(U_J(n)\). Use exactly the same definition for all
integral \(n\equiv1\bmod\mathfrak q\) positive at the real places in a slightly larger
archimedean box. All bounds in~\eqref{eq:34}--\eqref{eq:35} and~\eqref{eq:40} hold on its
support by the same argument. Choose a fixed smooth \(\chi\ge0\) compactly supported in the
scaled box \(\{z_\infty:|z_v|\asymp1,\ z_v>0\text{ for real }v\}\), with \(\chi(n/X^2)=1\)
for all products in~\eqref{eq:11}. Cauchy--Schwarz gives
\[
  \left|\sum_{n=pq}w_n U_J(n)\right|^2 \ll L^2\sum_{n\equiv1\bmod\mathfrak q}\chi(n/X^2)|U_J(n)|^2 .
  \tag{41}\label{eq:41}
\]
In particular the summands on the right have no primality condition or arithmetic weights.
The formulas for \(U_J\) only use smooth cutoffs and restrictions on the first columns and
on fixed residue classes.

\section{The second-column lattice}\label{sec:7}

In the expansion of \(U_J(n)\overline{U_J(n)}\) in~\eqref{eq:41},
maps \(1,2\) come from the first factor and maps \(3,4\) from the second.
Conjugation acts on the summand. In particular all four determinants equal
the same \(n\), even at a complex place. For fixed first columns
\(\mathbf r=(r_i)\), consider the lattice in coordinates~\eqref{eq:39}
\[
  \mathcal L_{\mathbf r}= \big\{(s_i)\in(J E_I)^4:\ \det(r_1,s_1)=\det(r_2,s_2)
    =\det(r_3,s_3)=\det(r_4,s_4)\big\}.
  \tag{42}\label{eq:42}
\]
The common determinant is the variable \(n\). The kernel has dimension five over \(F\)
because there are three independent equations. The module has rank five over \(O\), hence
rank \(5d\) over \(\mathbb Z\), in particular ten in an imaginary quadratic
field. No choice of an \(O\)-basis is needed. The remaining congruences give an empty set or a coset of a sublattice containing
\(q_0\mathcal L_{\mathbf r}\), for a fixed positive rational integer \(q_0\in\mathfrak q\).
This follows by reducing all equations \(n\equiv1,\ A_1\equiv A_2,\ A_3\equiv A_4\) on the
indicated modules. All later translations are in \(q_0\mathcal L_{\mathbf r}\).
For the covering argument of~\cite[\S6]{PWhilbert} the essential point
here is that each complex coordinate contributes two real dimensions
to both the domain and the image of the determinant differences.

There are \(O(X^{8d})\) quadruples of first columns by~\eqref{eq:6},~\eqref{eq:35} and the
nonzero-entry condition. For fixed \(\mathbf r\) the count in any constant enlargement
of~\eqref{eq:40} with \(|n_v|\ll X^2\) is
\[
  \ll X^{2d+8d\rho},
  \tag{43}\label{eq:43}
\]
by first counting \(n\), then using primitivity as after~\eqref{eq:40}.

\begin{coveringlemma}[Covering estimate]
Apart from \(\preceq X^{(8-1/20)d}\) such quadruples, the covering radius of
\(q_0\mathcal L_{\mathbf r}\) in its real span is \(O(X^{-9/25})\).
\end{coveringlemma}

\begin{proof}
Put \(h=X^{-41/100}\). First count quadruples with a nonzero vector
\(\mathbf t\in\mathcal L_{\mathbf r}\) of norm at most \(h\). Its common determinant \(u\)
cannot vanish. Otherwise \(t_i=v_i r_i\) with \(v_i\in J^2\), and \(|v_{i,v}|\ll h X^\rho\)
everywhere by~\eqref{eq:40}, forcing zero. There are \(O(X^{159d/100})\) possibilities for
\(u\ne0\), since \(|u_v|\ll X^2 h\).

For fixed \(u\), count one pair \((r,t)\) with \(\det(r,t)=u\). For \(t=(t_1,t_2)^t\) its
content
\(\mathfrak b=t_1 I^{-1}J^{-1}+t_2 I J^{-1}\) divides \((u)\). If both entries are nonzero,
split \(\|[t]_v\|\asymp U_v\ll h\) dyadically and put \(U=\prod_v U_v^{e_v}\). The norm
lower bound and polynomial entry sizes give only logarithmically many scales at each place.
For fixed content~\eqref{eq:6} gives
\[
  \#t\ll X^{2d}U^2/(N\mathfrak b)^2 .
\]
Differences in \(r\) are \(v t\) with \(v\in J^{-2}\mathfrak b^{-1}\),
\(|v_v|\ll U_v^{-1}\), giving \(O(1+N\mathfrak b/U)\) choices. Thus there are
\(\preceq X^{2d} h^d\) pairs. If one entry of \(t\) is zero, its content determines the
ideal of the other, giving \(\preceq1\) choices. One entry of \(r\) is fixed and the other
costs \(O(1+L\sqrt Y+L/\sqrt Y)\ll X^{31d/20}\). Taking the fourth power and summing over
\(u\) gives the claimed exceptional count since \(5\cdot159/100=8-1/20\).

For the other lattices the first minimum is at least \(h\). The full scaled second-column
lattice has covolume \(\asymp X^{-8d}\), including the squared scaling at a complex place.
The map to three consecutive differences of scaled determinants has bounded operator norm
by~\eqref{eq:40} and real rank \(3d\). Its image lattice lies in \((X^{-2}O)^3\), with
covolume at least a constant times \(X^{-6d}\). Orthogonally projecting along the kernel,
the kernel covolume is the full covolume times the normal Jacobian divided by the image
covolume. Thus \(\operatorname{covol}(\mathcal L_{\mathbf r})\ll X^{-2d}\). For the
successive minima Minkowski's second theorem gives
\[
  h^{4d}\mu_{4d+1}^{\,d}\ll X^{-2d},\qquad \mu_{4d+1}\ll X^{-9/25}.
  \tag{44}\label{eq:44}
\]
Among \(4d+1\) real-linearly independent vectors there must be five independent over \(F\)
in the unscaled space, since a four-dimensional \(F\)-space has rational dimension \(4d\).
Multiplying these five by an integral basis of \(O\) gives \(5d\) real-linearly independent
vectors of length \(O(X^{-9/25})\), by the real embedding isomorphism
\(F\otimes_{\mathbb Q}\mathbb R\simeq\mathbb R^{r_1}\times\mathbb C^{r_2}\).
The scaling commutes with field multiplication. Multiply by \(q_0\) and round in their
parallelepiped. This proves the covering estimate.
\end{proof}

By~\eqref{eq:32},~\eqref{eq:43}, the exceptional quadruples contribute in absolute value to
the right-hand moment without its \(L^2\) factor at most
\[
  \preceq X^{(10-1/20)d+9d\rho}.
  \tag{45}\label{eq:45}
\]

\section{Oscillation on the remaining lattices}\label{sec:8}

Let \(T_0=\max_v T_v=X^\theta\), attained at \(v_0\). By~\eqref{eq:1}--\eqref{eq:2}
\[
  5\le 1/\ell\le\theta\le d b_0.
  \tag{46}\label{eq:46}
\]
At each place two distances enter the phase, with either relative sign. Even when
their values coincide we can vary one while fixing the other. We first
do this by a real horizontal shear at \(v_0\), then approximate that shear
by a lattice vector. The steps in~\eqref{eq:50}--\eqref{eq:55} follow
\cite[\S7, (28)--(33)]{PWhilbert}. We detail the effect of the complex
coordinates on the approximation and the phase.

For each choice of signs in~\eqref{eq:12} and each nonexceptional
\(\mathbf r\), the summand has the form
\[
  \begin{gathered}
    \mathfrak a(\mathbf s)e^{iT_0 \Psi(\mathbf s)},\qquad \Psi=\sum_v(T_v/T_0)(\epsilon_v
      R_{12,v}+\epsilon'_v R_{34,v}),\\
    R_{ij,v}=d_{\mathcal H_v}((A_i^{-1}z)_v,(A_j^{-1}z)_v),
  \end{gathered}
  \tag{47}\label{eq:47}
\]
with signs in \(\{-1,1\}\). The amplitude contains \(\chi\), two chart weights, two height
cutoffs, the distance cutoffs and the normalized profiles of~\eqref{eq:12}. Regard it as a
smooth function on the real kernel of the determinant differences, extended by zero where
the cutoffs vanish. The congruences have been handled by the lattice coset.

\subsection{Smoothness and a horizontal direction}\label{sec:8.1}

In a ball of radius \(c_3 X^{-1/20}\) about any support point, for each fixed \(c_3\), the
following estimates hold in the scaled coordinates,
\[
  \|D^j\Psi\|\ll X^{10j\rho}\ (1\le j\le K+1),\qquad |\mathfrak a|+\|D\mathfrak a\|\ll X^{100K\rho}.
  \tag{48}\label{eq:48}
\]
The only nonlinear dependence of a point on its second column comes
from the modulus in the height. With
\(\alpha=a/(X\sqrt y),\ \gamma=c\sqrt y/X,\ \beta_1=b/(X\sqrt y),\ \delta_1=d'\sqrt y/X,\ \xi=x/y\),
put \(D_0=|\alpha-\gamma\xi|^2+|\gamma|^2\).
Then~\eqref{eq:34} reads
\[
  u=\frac{(\delta_1\xi-\beta_1)\overline{(\alpha-\gamma\xi)} -\delta_1\bar\gamma}{D_0},\qquad
    H=\frac{|\alpha\delta_1-\gamma\beta_1|}{D_0}.
  \tag{49}\label{eq:49}
\]
We have \(D_0\asymp\|[r]\|^2\). The scaled common determinant stays in a fixed annulus by
\(\chi\) and the bounded norm of the linear determinant maps. Derivatives of order \(j\ge1\)
of the height are \(O_j(\|[r]\|^{j-2})\) there, because the modulus has bounded real derivatives
of each fixed order on the annulus and a determinant derivative costs
\(O(\|[r]\|)\). The horizontal coordinate is real-linear in the second
column, with derivative \(O(1/\|[r]\|)\).
Thus each positive order costs \(O_j(X^\rho)\). Heights are between a positive constant and
\(O(X^{2\rho})\), and horizontal coordinates are \(O(X^{2\rho})\). Distances remain between
a constant times \(X^{-\rho}\) and 2 by the length element and the size of the ball.

Differentiating~\eqref{eq:5} gives derivatives of order \(j\ge1\) of \(\cosh R_{ij,v}\)
bounded by \(O_j(X^{(4+j)\rho})\), since the numerator is quadratic and heights are bounded
below. An order-\(u_1\) derivative of \(\operatorname{arcosh}\) costs
\(O_{u_1}(X^{2u_1\rho})\) as its argument minus one is \(\gg X^{-2\rho}\). The chain rule
gives the first bound in~\eqref{eq:48}. Recall that
\(a_{v,\pm}(r) \equiv 0 \text{ for } r \ge 1/4\), so the profiles and their derivatives
vanish beyond the support even on the enlarged ball. The undifferentiated profiles together
cost \(O(X^{d\rho})\). One derivative of a profile or distance cutoff costs an additional
\(O(X^{11\rho})\) in that bound. For the height cutoff use logarithmic differentiation on
the transition range. The chart weights have bounded derivatives by~\eqref{eq:8}, and the
scaled determinant cutoff has bounded derivatives. This proves~\eqref{eq:48}.

In the real span of~\eqref{eq:42} choose \(e\) supported only in the \(s_1\) slot at
\(v_0\), equal there to \([r_1]_{v_0}\). It lies in the kernel since the determinant
increment is zero. By~\eqref{eq:34} translation by \(e\) moves just the \emph{real
horizontal coordinate} of the first point at that place by \(-1\) per unit. The covering
estimate gives one vector for the entire quadruple,
\[
  V\in q_0\mathcal L_{\mathbf r},\qquad \|V-X^{-1/4} e\|\ll X^{-9/25}.
  \tag{50}\label{eq:50}
\]
It is nonzero by~\eqref{eq:40}. It can change \(n\), which is why~\eqref{eq:41} is used
before this step.

\subsection{Five possible derivative orders}\label{sec:8.2}

Let \(k_0=\lceil4\theta+2\rceil\). At every support point some \(k_0\le k\le k_0+4\le K\)
satisfies
\[
  |D_e^k\Psi|\gg X^{-2k\rho}.
  \tag{51}\label{eq:51}
\]
Indeed at \(v_0\) set
\[
  \begin{gathered}
    s_0=\frac{\Re(u_1-u_2)}{\sqrt{H_1H_2}},\qquad b_*=\frac{(H_1-H_2)^2+(\Im(u_1-u_2))^2}{H_1H_2},\\
    f_b(s)=\operatorname{arcosh}(1+(s^2+b)/2),
  \end{gathered}
\]
taking imaginary parts to be zero at a real place. At a complex place
the transverse term \((\Im(u_1-u_2))^2\) is fixed by the real shear,
as are both heights. Thus \(b_*\) is constant, and the only varying
part of \(\Psi\) is \(\pm f_{b_*}(s_0)\). The speed
\(-1/\sqrt{H_1H_2}\) of \(s_0\) has magnitude \(\gg X^{-2\rho}\).
Here \(0<s_0^2+b_*\ll1\).

Uniformly for \(b\ge0,\ 0<s^2+b\ll1\), put \(P_1=(s^2+b)(s^2+b+4)\),
\(g=f_b'=2s/\sqrt{P_1}\). Then \(\max(|g|,|g'|)\gg1\). For \(s^2\ge b\) use \(g\), and
otherwise use
\(g'=2(b(b+4)-s^4)/P_1^{3/2}\).
The differential identity
\[
  sP_1 g'+(sP_1'/2-P_1)g=0
  \tag{52}\label{eq:52}
\]
has polynomial coefficients of degrees 5 and 4, both monic. After \(j+4\) derivatives the
lowest derivative is \(g^{(j)}\), with coefficient
\((j+4)!(j+1)/j!\) by Leibniz's rule. The other coefficients, on
\(g^{(j+1)},\ldots,g^{(j+5)}\), are bounded in terms of \(K\) for the orders used. Downward
recursion from the five derivatives \(g^{(k_0-1)},\ldots,g^{(k_0+3)}\) now bounds
\(|g|+|g'|\) by a fixed multiple of their maximum. This proves~\eqref{eq:51} including
\(s_0=0\) or \(b_*=0\) separately.

Take \(M=\lfloor X^{1/5}\rfloor\). On any segment \(\mathbf s+t V,\ 0\le t\le M\), meeting
the support, choose \(k\) as in~\eqref{eq:51} at one support point. The total distance
traveled in the scaled space is \(O(X^{-1/20})\) and \(\|X^{1/4}V-e\|\ll X^{-11/100}\).
By~\eqref{eq:48} the variation and replacement error in the normalized order-\(k\)
directional derivative is
\(O(X^{-1/20+10(K+1)\rho})=o(X^{-2K\rho})\).
Consequently \(F_1(t)=T_0\Psi(\mathbf s+tV)\) has
\[
  \begin{gathered}
    X^{-b_1-1/100}\le |F_1^{(k)}(t)|\le X^{-b_1+1/100},\\
    b_1=k/4-\theta\in[1/2,2],\qquad 22\le k\le K.
  \end{gathered}
  \tag{53}\label{eq:53}
\]
The derivative has fixed sign on that entire segment. The order \(k\) can depend on the
segment. The translating vector is fixed for the quadruple.

\subsection{Differencing and the second moment}\label{sec:8.3}

The fixed sign in~\eqref{eq:53} survives differencing in the form of a
lower bound for the second derivative of the last phase. We claim that
uniformly over subintervals of \([1,M]\),
\[
  \left|\sum_t e^{iF_1(t)}\right| \ll M X^{-\omega}.
  \tag{54}\label{eq:54}
\]
Take \(r=k-2\) differences, with \(H=\lfloor X^{(b_1-1/8)/r}\rfloor\).
Its exponent lies in \([3/(8K),3/32]\), so \(H=o(M)\).
For a sum \(S\) as in~\eqref{eq:54}, extend its summand by zero, average \(H\) translates
and apply Cauchy--Schwarz. Expanding gives
\((|S|/M)^2\ll H^{-1}+H^{-1}\sum_{h=1}^H |S_h|/M\)
with \(S_h\) the difference sum over the intersection. Repeated squaring and Cauchy--Schwarz
give
\[
  (|S|/M)^{2^r}\ll_K H^{-1} +H^{-r}\sum_{1\le h_1,\ldots,h_r\le H}|S_{\mathbf h}|/M .
\]
The nonempty intersections are intervals on which all the arguments used are in the original
interval. Except for a proportion \(O_K(X^{-1/(32K)})\), all \(h_i\ge H X^{-1/(32K)}\). For
these tuples the second derivative of the final phase is the integral of \(F_1^{(k)}\) over
a translated box of sides \(h_i\). By the fixed sign its absolute value lies between
\(X^{-0.18}\) and \(X^{-0.11}\) for large \(X\). Indeed the limiting loss in the lower
exponent is at most \(1/8+1/100+1/32<0.18\), and \(1/8-1/100>0.11\).

If \(0<\lambda\le|f''|\le\mu<1\), an exponential sum of phase \(f\) on length at most \(M\)
is \(O((1+M\mu)\lambda^{-1/2})\). For \(t,t+1\) in the interval let
\(\Delta(t)=f(t+1)-f(t)\). Set aside the final endpoint and partition the remaining integers
according to
\[
  \operatorname{dist}(\Delta(t), 2\pi\mathbb{Z}) \le \sqrt{\lambda} \quad\text{or}\quad
    \operatorname{dist}(\Delta(t), 2\pi\mathbb{Z}) > \sqrt{\lambda}.
\]
The monotone \(f'\) crosses \(O(1+M\mu)\) neighborhoods of multiples of \(2\pi\) of radius
\(\sqrt\lambda\), each with preimage containing \(O(1+\lambda^{-1/2})\) integers. The same
bounds hold for the monotone increments \(\Delta(t)\), since
\(\Delta'(t)=\int_0^1 f''(t+u)\,du\) has fixed sign and magnitude between \(\lambda\) and
\(\mu\). This bounds the first class by direct counting. On each complementary interval the
increments \(f(t+1)-f(t)\) are monotone and stay between consecutive such neighborhoods,
deleting endpoints if necessary. Telescoping with \(1/(e^{i(f(t+1)-f(t))}-1)\) costs
\(O(\lambda^{-1/2})\) by its supremum and variation. Thus the good difference sums divided
by \(M\) are \(O(X^{-0.02})\). Including the other tuples and taking the \(2^r\)-th root
gives~\eqref{eq:54} with~\eqref{eq:2}.

The supremum plus total variation of \(\mathfrak a\) along a segment is \(O(X^{100K\rho})\)
by~\eqref{eq:48}. By partial summation the weighted estimate saves \(X^{-\omega+100K\rho}\)
relative to \(M\). Write \(\mathcal W\) for the summand in~\eqref{eq:47}
and \(\mathscr C\) for the coset of admissible second columns. Averaging
over all starting points in this coset, including those outside the original
support, gives the identity
\[
  \sum_{\mathbf s\in\mathscr C} \mathcal W(\mathbf s)
    =\frac1M\sum_{\mathbf s\in\mathscr C}\sum_{t=1}^M
    \mathcal W(\mathbf s+tV).
  \tag{55}\label{eq:55}
\]
The support is bounded and~\eqref{eq:50} preserves the coset. The contributing starts are in
fixed enlargements of~\eqref{eq:40} with common determinant bounded by \(O(X^2)\) at each
place, since \(M\|V\|\ll X^{-1/20}\). Thus~\eqref{eq:43} still counts them.
Summing the segment estimate over these starts, over \(\mathbf r\) and
over the finitely many signs, and adding the exceptional contribution
\eqref{eq:45}, gives the second moment bound
\[
  \begin{aligned}
    &\sum_{n\equiv1\bmod\mathfrak q}\chi(n/X^2)|U_J(n)|^2 \\
    &\quad\preceq X^{10d}\big\{X^{-d/20+9d\rho} +X^{-\omega+(100K+8d)\rho}\big\}\\
    &\quad\preceq L^{10} X^{-\omega/2}.
  \end{aligned}
  \tag{56}\label{eq:56}
\]
In~\eqref{eq:41} this saves \(X^{-\omega/4}\) after taking the square root.
Restoring~\eqref{eq:32}--\eqref{eq:38} and the finite chart sum proves the signed estimate
\[
  \left|\sum_{n=pq}w_n S_{n^2}(k_*)\right| \preceq B^{1/2}L^6 X^{-\rho/2}.
  \tag{57}\label{eq:57}
\]
As in~\cite[(34)--(35)]{PWhilbert}, the saving is uniform in the bounded
weights. All cancellation takes place in the inner sum of~\eqref{eq:55},
after the weights have disappeared.

\section{The two height ranges}\label{sec:9}

From~\eqref{eq:30},~\eqref{eq:57}, and \(a_0\ge2\), for the reduced points in~\eqref{eq:14}
we have
\[
  |f(z)|^2\preceq B/L+B^{1/2}L^{a_0}X^{-\rho/2} \preceq B^{1-1/b_0-\eta}.
  \tag{58}\label{eq:58}
\]
Indeed \((a_0+1)/b_0=1/2\) and
\[
  \ell\rho/(2d)-(a_0+1)\eta \ \ge\ \rho/(2d b_0)-\rho/(200d b_0)>0 .
\]
For the automorphic tensors constructed in Section~\ref{sec:10}, the Fourier expansion
in Section~\ref{sec:11} gives the complementary estimate
\[
  |f(z)|^2\preceq B^{1/3}+B/Y.
  \tag{59}\label{eq:59}
\]
For \(Y>L^{11/10}\) this is \(\preceq B^{1-1/b_0-\eta}\). Both estimates use only
an upper bound for the norm of each tensor. Thus a bounded sum of such tensors
satisfies the same estimate for its squared modulus. Taking square roots and using
\(P=B^2\) gives~\eqref{eq:3}.

\section{Components and Hecke conventions}\label{sec:10}

A classical form is given on a single component. To apply~\eqref{eq:13} and
\eqref{eq:59} together we must control how many adelic eigenvectors are needed
on that component. We use the component argument of~\cite[\S9.1]{PWhilbert},
distinguishing the modulus defining the quotient from the ray on which we compare
Hecke eigenvalues. For the cuspidal decomposition of
\(\mathrm{GL}_2\) see~\cite{GJ} and~\cite[Chapter~2]{JL}, in particular
\cite[Proposition~11.1.1]{JL} for multiplicity one.

\subsection{The classical quotient}\label{sec:10.1}

Write \(K_f^0=\mathrm{GL}_2(\widehat O)\). Fix a modulus \(\mathfrak q_1\) in terms
of \(F\) alone such that a
unit congruent to 1 modulo \(\mathfrak q_1\) is a square of a unit. For each nonsquare class
in the finite group \(O^\times/(O^\times)^2\), choose an odd prime at which a representative
is a nonsquare by Chebotarev for its quadratic extension. Take the product of the chosen
primes. Put
\[
  K_f^1=\{k\in K_f^0:\det k\equiv1\bmod\mathfrak q_1\}.
\]
Use the quotient of \(\mathrm{GL}_2(\mathbb A_F)\) on the left by \(\mathrm{GL}_2(F)\), on
the right by the archimedean center,
\(\prod_{v\ \mathrm{real}}\mathrm{SO}(2)\prod_{v\ \mathrm{complex}}\mathrm{SU}(2)\), and
\(K_f^1\). By determinant and strong approximation for \(\mathrm{SL}_2\), its components
correspond to \(\mathrm{Cl}^+_{\mathfrak q_1}(F)\). At a prime
\(\mathfrak p\nmid\mathfrak q_1\) the index-\(\mathfrak p\) correspondence
translates these classes by \([\mathfrak p]\) (or its inverse for the opposite
action). Hence it preserves each component precisely on the identity ray.
A totally positive generator alone need not represent this ray. For
example, take \(O=\mathbb Z[i]\) and \(\mathfrak q_1=(3+2i)\).
Modulo \(\mathfrak q_1\) we have \(i=5\) in \(\mathbb F_{13}\). The
units have distinct images \(1,5,12,8\), whereas \(2+i\) maps to \(7\).
Thus the principal prime \((2+i)\) moves the identity component.

On the identity component with positive determinants at the real places, the integral invertible matrices acting have
totally positive unit determinant \(1\bmod\mathfrak q_1\). Dividing by a scalar unit gives
exactly the \(\Gamma\) action. The remaining central action factors through a finite group
by ray class finiteness.

Equip this finite union with the invariant measures of the effective component groups.
Equivalently, for a fixed central character take the automorphic norm modulo the full
center. The squares of absolute values then descend, and the two integrations differ by a
fixed factor. Indeed the finite central action has image a quotient of
\[
  F^\times\backslash\mathbb A_F^\times/ \big(F_\infty^\times\{u\in\widehat O^\times:u1_2\in
    K_f^1\}\big).
\]
Passing to its quotient averages over a finite group, with any stabilizer multiplicities
incorporated by the pushforward measure. There are only finitely many component
normalizations. The same norm comparison holds for any fixed smaller open compact in the
finite factors.

Extending a classical form or one of its unit projections below by zero
on the other components changes its norm by a fixed factor. The extension
is cuspidal. Indeed unipotent integration preserves the component. On the
identity component, after a rational change of representative it is integration along the
unipotent of a rational cusp. The finite coordinates of this unipotent can be reduced into
the stabilizing compact by additive strong approximation, leaving the classical constant
term over the corresponding translation lattice. A finite-index change of that lattice only
repeats the integral. Thus the integral vanishes. We decompose each extension
first under the finite central action and then in the cuspidal spectrum.
These projections commute with the unramified Hecke operators. The archimedean
central characters are trivial.

Suppose first that the form is a joint eigenfunction for the full correspondences
of~\eqref{eq:9} without congruences at totally positive principal primes.
More generally, the eigenconditions may be imposed just on the identity narrow
ray of a prescribed modulus \(\mathfrak r\). In the first case take
\(\mathfrak r=(1)\). Before extending by zero, project the classical form onto
the characters of \(O^{\times,+}/(O^\times)^2\), acting by \(\operatorname{diag}(u,1)\).
These matrices normalize \(\Gamma\), square units act trivially on the quotient,
and conjugation preserves each full correspondence. On one projection, changing a
generator by a totally positive unit therefore changes the eigenvalue by a common
unit-character factor. This permits a choice of generator even if the hypothesis
specifies only one per prime. Work with one nonzero projection at a time.

For the comparison of eigenvalues set
\(\mathfrak t=\operatorname{lcm}(\mathfrak q_1,\mathfrak r)
=\mathfrak q_1\cap\mathfrak r\) and \(\mathcal C=\mathrm{Cl}^+_{\mathfrak t}(F)\).
A prime \(\mathfrak p\) in the identity class of \(\mathcal C\) has a
generator \(p\) positive at
every real place with \(p\equiv1\bmod\mathfrak t\). Its class modulo \(\mathfrak q_1\)
is trivial. On the identity component its normalized unramified operator is the
classical correspondence of determinant \(p\). Indeed the determinant-\(p\)
basis maps of the index-\(\mathfrak p\) submodules lie in the local factors of
\(K_f^1\) away from \(\mathfrak p\) and represent the index-prime cosets once
each at \(\mathfrak p\). Left translation by the inverse rational map restores
the finite representative and acts by the same inverse at infinity. Since the
other components are preserved as well, the extension by zero is an eigenvector.

Let \(\pi,\pi'\) be two constituents of this extension and write
\(\lambda_\pi(\mathfrak p)\) for the trace of the unitary-normalized Satake
class. As \(s\downarrow1\) through real values,
\[
  \begin{gathered}
    \sum_{\substack{\mathfrak p\nmid\mathfrak t\\{}[\mathfrak p]=1\ \text{in}\ \mathcal C}}
      \frac{\Re(\lambda_\pi(\mathfrak p)\overline{\lambda_{\pi'}(\mathfrak p)})}{(N\mathfrak p)^s}\\
    \quad{}=\frac{\#\{\chi\in\widehat{\mathcal C}:\pi\otimes\chi\simeq\pi'\}}{|\mathcal C|}
      \log\frac1{s-1}+O_{\pi,\pi',F,\mathfrak t}(1).
  \end{gathered}
  \tag{60}\label{eq:60}
\]
To see this, let \(S_{\mathfrak t}\) be the primes dividing \(\mathfrak t\).
Average \(\log|L_f^{S_{\mathfrak t}}(s,(\pi\otimes\chi)\times
\widetilde{\pi'})|\) over all of \(\widehat{\mathcal C}\), omitting these
local factors. Orthogonality selects the identity ray in the linear prime terms.
They converge absolutely for \(s>1\) by Cauchy--Schwarz and~\eqref{eq:66},
proved independently below. The terms of degree at least two are absolutely
summable at \(1\) by~\cite[Theorem~1]{BB}, since \(2(1-2\cdot7/64)=25/16>1\).
The same estimate permits omission of primes of residue degree at least two.

The Rankin--Selberg pole criterion~\cite{JS,JSII,Br} gives a simple pole
at \(1\) precisely for the indicated twists. In the regular case the value is
nonzero by~\cite[Theorem~5.2]{Sh}. The omitted local factors are regular and
nonzero there by the local bounds in~\cite{BB}. This proves~\eqref{eq:60}.
Both constituents come from the same unit projection, so their prime
traces agree on this ray. The left side therefore equals the self-pair sum.
For the latter the trivial character contributes \(1/|\mathcal C|\) to the
logarithmic coefficient. Comparing coefficients for fixed
\(\pi,\pi',\mathfrak t\) gives a twist relating \(\pi\) and \(\pi'\).
Only existence is needed here, and agreement at all degree-one primes in this
ray suffices.

Suppose instead that the form is a joint eigenfunction for the local spherical
\(\mathrm{SL}_2\) Hecke algebras at almost all finite places. At such a prime \(\mathfrak p\nmid\mathfrak q_1\), the double coset of
\(\operatorname{diag}(\varpi,\varpi^{-1})\) preserves each component and gives the classical
correspondence there, by strong approximation for \(\mathrm{SL}_2\). Its right cosets can be
represented by rational determinant-one matrices integral elsewhere. On a
\(\mathrm{GL}_2(O_{\mathfrak p})\)-fixed line its sum agrees with the \(\mathrm{GL}_2\)
double-coset sum for the same diagonal matrix. A left compact factor can be written as a
determinant-one compact factor times a diagonal unit commuting with that matrix, and cosets
of determinant-one representatives agree modulo one compact exactly when they agree modulo
the other. For Satake parameters \(\alpha,\beta\) and \(q=N\mathfrak p\) the unnormalized
eigenvalue is
\[
  q(\alpha/\beta+1+\beta/\alpha)-1.
  \tag{61}\label{eq:61}
\]
Indeed remove the scalar coset from the sum over index \(q^2\) and translate by the inverse
central uniformizer. Thus all constituents have the same multiset
\(\{1,\alpha/\beta,\beta/\alpha\}\) almost everywhere. By~\cite[Theorem~4.1.2]{R} they are
twists of one another.

In either convention every twist \(\pi'=\pi\otimes\chi\) so obtained has
finite conductor dividing the original \(\mathfrak q_1\). Indeed the
\(K_f^1\)-fixed spaces split under \(K_f^0/K_f^1\) into determinant characters.
At a finite place \(v\) choose types \(\nu_v,\nu'_v\) occurring in the two
spaces and extend each character of the units by the value \(1\) on a
uniformizer. Then
\[
  \pi'_v\otimes(\nu'_v)^{-1}
  \simeq(\pi_v\otimes\nu_v^{-1})\otimes
          \bigl(\chi_v\nu_v(\nu'_v)^{-1}\bigr).
\]
Both untwisted representations are spherical and generic. Their inducing
characters are unramified by~\cite[Lemma~3.9]{JL}, so the intervening
character is unramified as well.
Thus \(\chi_v=\nu'_v/\nu_v\) on units and its conductor exponent is at most
\(v(\mathfrak q_1)\), in particular zero at primes dividing
\(\mathfrak t\) but not \(\mathfrak q_1\) in the first convention.
At infinity the central characters give \(\chi_v^2=1\), leaving only signs at
the real places. Hence all possible twists, including self-twists, factor through
\(\mathrm{Cl}^+_{\mathfrak q_1}(F)\).

There is at most one spherical line after each local untwisting and one
archimedean weight-zero line, with either reflection parity allowed at a real
place. Cuspidal multiplicity one, the fixed number of determinant types and
the finitely many unit projections thus give \(O_F(1)\) pure tensors.
The projections are orthogonal in the corresponding invariant norms,
so each tensor has bounded norm. They preserve the joint Laplace eigenvalues. Smoothness gives
pointwise equality on restriction to the original component, with no lower
bound required for the mass of a tensor on that component.

\subsection{Working on the charts}\label{sec:10.2}

For each of these tensors, or an adelic fixed-level newform in the theorem, take a fixed
open compact under which the vector \(\Phi\) is invariant. It can be chosen common to the
bounded list, and equal to the full compact outside finitely many places. By the same
determinant and strong approximation description there are finitely many component
representatives \(g_f\). We can take positive archimedean representatives \(g_z\) with local
matrices \(\left(\begin{smallmatrix}y_v&x_v\\0&1\end{smallmatrix}\right)\). Thus it suffices
to consider \(\Phi(g_z,g_f)\). For the classical case only the original component is needed.

For each \(g_f\) the subgroup of \(\Gamma\) stabilizing this restriction contains a fixed
principal congruence subgroup. Hence~\eqref{eq:7} reduces the problem to finitely many
\(\gamma_0\sigma_I z\), with \(\gamma_0\in\Gamma\) from fixed coset representatives. By
rational left invariance the resulting functions in chart coordinates are
\[
  f(z)=\Phi(g_z,g_f'),\qquad g_f'=(\gamma_0\sigma_I)^{-1} g_f .
  \tag{62}\label{eq:62}
\]
With these representatives fixed, choose \(\mathfrak q\) in~\eqref{eq:9}
divisible by \(\mathfrak q_1\) and of norm \(>100^d\), before selecting
the primes in~\eqref{eq:11}. Require at each exceptional finite place that
every map in
\(\operatorname{End}(E_I)\) locally congruent to \(1_2\bmod\mathfrak q\) is carried by
conjugation by \((g_f')^{-1}\) into the stabilizing compact there. This is possible by
openness for the finite list. Include among the exceptional places the level, the different,
and the nonstandard lattices and representatives. Away from them \(E_I\) is standard and
\(g_f'\) is integral invertible. This gives \(\Gamma_I(\mathfrak q)\)-invariance, and the
\(L^2\) norm on this cover is bounded by a fixed constant times the adelic norm by
integration over a component and the fixed finite covering degree. For the latter assertion,
the determinant-one subgroup has finite index in the acting group modulo scalar matrices
since the possible determinants are units modulo squares, with at most a further fixed
finite-index condition at the compact. The residual central quotient is finite.

For \(p\) in~\eqref{eq:11}, the usual unramified \(\mathrm{GL}_2\) correspondence
on~\eqref{eq:62} is exactly~\eqref{eq:9}. The right cosets at that place classify submodules
as in Section~\ref{sec:3}, with local basis change \(g_f'\). Take the rational
representatives \(A\equiv1_2\bmod\mathfrak q\) of~\eqref{eq:9}. At the exceptional places
\((g_f')^{-1}A g_f'\) is in the compact, and at the other places away from \(p\) this holds
by integrality. At \(p\) these matrices run once over the index-prime cosets. Rational left
translation by \(A^{-1}\) gives \(A^{-1}z\) in~\eqref{eq:62}. This proves the needed
eigencondition for each tensor separately. Their eigenvalues at these primes
need not agree. In the classical case the compacts, representatives, exceptional
places and amplifier modulus depend only on \(F\). The auxiliary modulus
\(\mathfrak t\) entered only in the comparison~\eqref{eq:60}.

\section{A Fourier estimate in every chart}\label{sec:11}

We prove~\eqref{eq:59} for~\eqref{eq:62}, following the Fourier bound~\cite[\S8]{BHMM} with
the finite places of the chart kept explicit. This also accounts for the
determinant-character lines of Section~\ref{sec:10}. Let \(S\) be a fixed finite set of
finite places containing all the exceptional ones, and translate \(\Phi\) at the finite
places by \(g_f'\). The resulting tensor has the same norm, is spherical outside \(S\), and
is fixed at \(S\) by fixed open subgroups. We may assume unit norm in its central-character
space by homogeneity.

\subsection{Whittaker normalization}\label{sec:11.1}

Use the additive character from the trace with finite conductor the inverse different. At
infinity use, up to phases of modulus one and fixed constants,
\[
  W_v(u)= \frac{|u|^{e_v/2}K_{i\tau_v}(2\pi e_v |u|)}
    {|\Gamma(e_v/2+i\tau_v)\Gamma(e_v/2-i\tau_v)|^{1/2}}.
  \tag{63}\label{eq:63}
\]
This is the weight-zero Whittaker formula following~\cite[(8.4)]{BHMM}, with a possible sign factor at
real places. Its local squared integral against multiplicative Haar measure is a fixed
positive constant by the Mellin identity
\[
  \int_0^\infty K_{i\tau}(x)^2x^{s-1}dx
    =2^{s-3}\frac{\Gamma(s/2)^2\Gamma(s/2+i\tau)\Gamma(s/2-i\tau)} {\Gamma(s)}
\]
at \(s=e_v\). The convergence condition \(s>2|\Im\tau_v|\) follows from~\cite{BB}. At
\(v\in S\) normalize the translated local function by
\(\int_{F_v^\times}|W_v(\operatorname{diag}(u,1))|^2\,d^\times u=1\).
It is bounded on this diagonal by a fixed constant. Indeed its value is unchanged on a fixed
open subgroup of unit multiples of \(u\), of fixed positive multiplicative volume. It also
vanishes for \(v(u)<-c_v\) with \(c_v\) fixed, since right invariance by a fixed open
subgroup of upper translations forces the local additive character to be trivial on \(u\)
times that subgroup whenever the value is nonzero. We take \(c_v\ge0\).

For \(v\notin S\) finite normalize the spherical Whittaker function to have value 1 at the
identity. For \(\xi\ne0\) integral outside \(S\), write
\(\mathfrak m(\xi)=\prod_{\mathfrak p\notin S}\mathfrak p^{v_{\mathfrak p}(\xi)}\) (finite
primes only), and put
\(\mathfrak b=\prod_{\mathfrak p\in S}\mathfrak p^{-c_{\mathfrak p}}\).
For \(j\ge0\) the unramified formula~\cite[Theorem~5.4]{CS} on
\(\operatorname{diag}(\varpi^j,1)\) gives \(q^{-j/2}\lambda_\pi(\mathfrak p^j)\),
where \(q=N\mathfrak p\). For \(j<0\) it gives zero. Whittaker expansion
and uniqueness~\cite[\S11]{JL} therefore give
\[
  |f(z)|\ll |c_\pi|\sum_{0\ne\xi\in\mathfrak b} \frac{|\lambda_\pi(\mathfrak
    m(\xi))|}{\sqrt{N\mathfrak m(\xi)}} \prod_{v\mid\infty}|W_v(\xi_v y_v)| .
  \tag{64}\label{eq:64}
\]
Here \(\lambda_\pi(\mathfrak p^j)\) is the complete symmetric polynomial of degree \(j\) in
the two Satake parameters, extended multiplicatively away from \(S\). The archimedean
translation gives an additive phase. The ordinary cusp width or change of ideal class has
already been included in the fixed finite translation of~\eqref{eq:62}.

Two different estimates enter the Fourier bound. A lower bound for the
adjoint value controls the normalization of the vector, while an upper
mean square controls its Hecke coefficients. In our notation these estimates
give
\[
  \begin{aligned}
    |c_\pi|&\ll_\epsilon B^\epsilon,\\
    D^S(1+u)&:=\sum_{(\mathfrak m,S)=1} \frac{|\lambda_\pi(\mathfrak m)|^2}{(N\mathfrak m)^{1+u}}
      \ll_{u,\epsilon} B^\epsilon \qquad(u>0).
  \end{aligned}
  \tag{65}\label{eq:65}
\]
The sum runs over nonzero integral ideals prime to \(S\). For the first bound use the
canonical norm formula of Michel--Venkatesh~\cite[pp.~191--192, (2.2)--(2.5) and
Lemma~2.2.3]{MV}. In that formula the completed adjoint value at 1 multiplies the product of
diagonal squared norms each divided by \(\zeta_v(1)L_v(1,\pi,\mathrm{Ad})/\zeta_v(2)\).
Outside \(S\) at finite places the normalized local quotient is one by the unramified
formula. At infinity the adjoint factors in the completed value cancel those in the local
quotients, and~\eqref{eq:63} has fixed squared norm. At \(S\) the adjoint factors at 1 are
bounded above and below by positive constants in absolute value, by the local Euler factors
and the all-place estimate of~\cite[Definition~1 and Theorem~1]{BB}.
Indeed the inverse roots have size at most \((N\mathfrak p)^{2\cdot7/64}\).
For the symmetric-square functional equation used in that estimate
see Shahidi~\cite{ShII} and~\cite[(3.4)]{BB}. Thus
\[
  1\asymp |c_\pi|^2 L_f(1,\pi,\mathrm{Ad}),
\]
where \(L_f\) omits infinity. The unconditional adjoint value bound~\cite[(2.4)]{MV} gives
\(L_f(1,\pi,\mathrm{Ad})\gg_\epsilon C(\pi)^{-\epsilon}\) in terms of analytic conductor.
That conductor is polynomial in \(B\), since the finite conductors are bounded by
Section~\ref{sec:10} or by the fixed level. This gives the first bound, allowing ineffective
constants.

For the second estimate the local Rankin--Selberg factors~\cite{JPSS}
and a geometric series identity give
\[
  D^S(s)=L_f^S(s,\pi\times\widetilde\pi)/\zeta_F^S(2s) \qquad (\Re s>1).
  \tag{66}\label{eq:66}
\]
Indeed for an unramified unitary pair \(\alpha,\beta\) we have \(|\alpha\beta|=1\), and the
generating function for the absolute squares of the complete symmetric polynomials has
numerator \(1-z^2\) and denominator \(\prod_{\mu,\nu\in\{\alpha,\beta\}}(1-\mu\bar\nu z)\),
counting multiplicities. Here unitarity identifies the contragredient
parameters with the conjugates as multisets. The identity holds initially
far to the right. The quotient is holomorphic for \(\Re s>1\) by
Rankin--Selberg theory~\cite{JS,JSII,Br}. Landau's theorem for series
with nonnegative coefficients thus gives convergence throughout this
half-plane.

We also need a bound uniform in \(\pi\). For \(0<u<1\) the
Phragm\'en--Lindel\"of principle gives \(D^S(1+u/2)\ll_u B^{O_u(1)}\).
Indeed the completed convolution, with its poles removed, has order one
and satisfies the Rankin--Selberg functional equation~\cite[\S1]{Br}.
The full finite Rankin--Selberg function is uniformly bounded at
\(\Re s=2\) by~\cite{BB}, has polynomial growth in \(B(1+|\Im s|)\) on \(\Re s=-1\) by
Stirling's formula and the functional equation, and is of finite order in the strip after
removal of the poles at \(0,1\). The shifts at infinity have bounded real parts by~\cite{BB}
and imaginary parts polynomial in \(B\), and the finite conductor is bounded. At bounded
gamma arguments the inverse gamma factors are bounded and the reflected numerator has
arguments in a fixed right half-plane. Removing the finitely many factors at \(S\) at
\(1+u/2\) is harmless.

For any fixed integer \(h\ge1\), at a prime of norm \(q\) the tail after 1 of the factor of
\(D^S(1+u)\) is \(O_u(q^{-1-u+2\cdot7/64})\). At sufficiently large primes raising the
factor to the \(h\)-th power multiplies the tail by at most \(2h\le q^{u/2}\), absorbed by
the tail at \(1+u/2\). The finitely many smaller primes cost a constant by~\cite{BB}. Thus
\(D^S(1+u)^h\ll_{h,u} D^S(1+u/2)\). Taking \(h\) large proves~\eqref{eq:65}, with \(u\ge1\)
covered by monotonicity.

\subsection{Independent archimedean scales}\label{sec:11.2}

Use the local Bessel estimate~\cite[(8.5)]{BHMM} in the scale of~\eqref{eq:63},
\[
  |W_v(u)|\ll \begin{cases}
    \min\{T_v^{1/6},\,T_v^{1/4}\bigl|2\pi e_v |u|-T_v\bigr|^{-1/4}\}, & |u|\le T_v,\\
    e^{-c|u|}, & |u|>T_v.
  \end{cases}
  \tag{67}\label{eq:67}
\]
Changing the turning point from \(|\tau_v|\) to \(T_v\) moves it by \(O(1)\) within the
capped range. For complex places the extra range up to \(T_v\) is covered by the exponential
bound beyond the cutoff of~\cite{BHMM}. Bounded complementary parameters are included
by~\cite{BB}.

Since the majorant in~\eqref{eq:64} is unchanged by reindexing by units, balance the heights
for this sum by
\[
  y_v\asymp T_v^{\log Y/\log B}.
  \tag{68}\label{eq:68}
\]
For bounded \(B\) the estimates can instead use comparable fixed target scales when \(Y\) is
bounded, and \(y_v\asymp Y^{1/d}\) when \(Y\) is large. Apply Cauchy--Schwarz with
coefficient weight
\(\prod_v(1+|\xi_v y_v|^{e_v})^{-\alpha}\), \(0<\alpha<1/4\).
At a fixed full principal ideal \((\xi)\), group generators by
\(2^{j_v}\le1+|\xi_v y_v|^{e_v}<2^{j_v+1}\), \(j_v\ge0\). Their count is
\[
  \ll_\alpha \left(\frac{\prod_v2^{j_v}}{Y N\xi}\right)^\alpha .
\]
The ratio is bounded below in a nonempty box, and the possible log absolute values lie in a
translate of the unit lattice in a simplex of side bounded by a constant plus the logarithm
of the ratio, with bounded torsion multiplicity. Summing the squared weights over the bins
costs \(O_\alpha((Y N\xi)^{-\alpha})\). Since
\(N\xi=N\mathfrak m(\xi)\prod_{\mathfrak p\in S}(N\mathfrak p)^{v_{\mathfrak p}(\xi)}\),
summing over the valuations at \(S\) is a convergent product of geometric series. The
squared coefficient factor without \(c_\pi\) is therefore
\(\ll_\alpha Y^{-\alpha}D^S(1+\alpha)\).

For the Whittaker factor set \(U_v=T_v/y_v\). In \(|\xi_v|\le U_v\), group by integer bins
\(k\ge0\) of the radial distance
\(\big||\xi_v|-T_v/(2\pi e_v y_v)\big|\in[k,k+1)\). Outside this range use annuli
\(k U_v<|\xi_v|\le(k+1)U_v,\ k\ge1\). The number of lattice points in a product of bins is
at most a constant times the product of the local bounds
\[
  (1+U_v)^{e_v-1}\quad\text{inside},\qquad k^{e_v-1}(1+U_v)^{e_v}\quad\text{outside}.
\]
Indeed thicken by the bounded diameter of a fundamental parallelotope for \(\mathfrak b\)
and compare volumes of disjoint translates. This accounts for the circumference at complex
places.

We now use these local counts to sum the squared profiles with reciprocal weights. In a
single factor,~\eqref{eq:67} gives an inside sum
\[
  \begin{aligned}
    &\ll_\alpha T_v^{2e_v\alpha}(1+U_v)^{e_v-1} \left(T_v^{1/3}+ \sum_{1\le k\le U_v} T_v^{1/2}(k
      y_v)^{-1/2}\right) \\
    &\ll_\alpha T_v^{2e_v\alpha}(T_v^{e_v/3}+U_v^{e_v}).
  \end{aligned}
\]
The sum over \(k\ge1\) in parentheses is \(O(U_v)\). We bound the cross term using
\(U_v T_v^{1/3} \le T_v^{2/3} + U_v^2\) for \(e_v = 2\).
The outside sum satisfies the same bound by exponential decay. From~\eqref{eq:68}, either
\(U_v\gg T_v^{1/3}\) for every \(v\), or \(U_v\ll T_v^{1/3}\) for every \(v\), according as
\(Y\le B^{2/3}\) or \(Y>B^{2/3}\). Thus the product is
\[
  \ll_\alpha B^{2\alpha}(B^{1/3}+B/Y).
\]
Equations~\eqref{eq:64}--\eqref{eq:65}, \(Y\gg1\), and arbitrarily small \(\alpha\)
prove~\eqref{eq:59}. All finite choices of charts, translates and constituents cost only a
fixed factor. Combining with~\eqref{eq:58} proves~\eqref{eq:3}--\eqref{eq:4}.
\hfill\(\square\)

\appendix
\section{Scope and limits of the counting argument}\label{sec:limits}

The savings are \(\eta/4\) in the weighted
product \(P=\prod_v(1+\lambda_v)^{e_v}\) and \(\eta/2\) in the single Bianchi eigenvalue.
For example, at \(d=m=2\),
\[
  \delta_{\mathrm{Bianchi}} =\frac{1}{2\cdot 10^{10}\cdot 2\cdot 6^2\cdot160^3\cdot 2^{160}} .
\]
The power is small because the derivative test takes many square roots.
The constants may depend on the field and, in the adelic case, on the
fixed level. We obtain no uniform saving as the field or level varies.
The argument uses cuspidality, sphericity and the Hecke eigenconditions
of Section~\ref{sec:10}. It allows arbitrary class number and bounded
local parameters. The examples below isolate limitations of the counting
arguments. They give no lower bound for the sup-norm of an eigenfunction.

\subsection{The two critical scales}

Use \(a_0=2m-2\), \(B=P^{1/2}\) and the distance products \(A,C,D=AC^2\) of
Section~\ref{sec:4}. Consider a calculation permitted to use only
\[
  G\preceq L^2+L^4 A+L^6 A^2 C^2,\qquad G=0\text{ if }C<c L^{-a_0},
\]
for the nonparabolic square determinants, followed by absolute values with kernel cost
\(B^{1/2}D^{-1/2}\). These are~\eqref{eq:25},~\eqref{eq:21} and~\eqref{eq:29}.
Here \(\preceq\) includes the divisor and unit losses of~\eqref{eq:25}.
Even complete cancellation at distance one leaves a small-scale obstruction.

Indeed take the numerical parameter configuration with one complex frequency of order
\(B^{1/2}\), the others of bounded size, \(A=1\), and a single complex radius equal to
\(C=c'\max(L^{-a_0},B^{-1/2})\), where \(c'>\max(1,c)\) is fixed. The other radii are 1. For
polynomially growing \(L\) these are admissible counting scales up to dyadic constants. The
bounds allow \(G\) of order \(L^4\). Even if the diagonal term \(B/L\) and just this one box
are retained, the resulting upper-bound budget can be as large as
\[
  \max\big\{B/L,\ B^{1/2}\min(L^{a_0},B^{1/2})\big\} \ \ge\ B^{1-1/(2a_0+2)} .
\]
For \(L\le B^{1/(2a_0+2)}\) use the first term and otherwise the second. This proves a
limitation of the numerical inequalities, without asserting the existence of matrices
saturating them or of a spectrum with prescribed frequencies. Near the optimizing length the
radius is much smaller than \(X^{-\rho}\), so the large-distance estimate~\eqref{eq:57} by
itself cannot remove this term. The line count in~\eqref{eq:26} is used precisely here.

For \(m=2\), the same numerical obstruction at \(C=A=1\) arises independently from \(G\) of
order \(L^6\). The allowed contribution there is \(B^{1/2}L^2\), whose maximum with \(B/L\)
is at least \(B^{5/6}\). This explains the separate use of~\eqref{eq:57}.

\subsection{Why the auxiliary congruence is necessary}

In the principal chart at \(x=0,\ y=1\) at all places, for every product \(n\) take
\[
  \gamma=\begin{pmatrix}0&-n\\n&0\end{pmatrix}.
\]
It has determinant \(n^2\), nonzero lower left entry, and discriminant \(-4n^2\ne0\). It
fixes the point by~\eqref{eq:5}. Thus no positive lower bound on \(C\) holds for the
unrestricted set of such matrices. Its trace quotient is the integer zero. The matrix is
excluded by~\eqref{eq:9}, since its diagonal entries are zero modulo
\(\mathfrak q\). On the cover an integral trace quotient must equal \(2\)
by the argument for~\eqref{eq:21}. The lift to the cover has fixed cost, including above elliptic
points.

\subsection{Separation of conjugate denominators}

Over \(\mathbb Z[i]\), allow both \(2+i\) and \(2-i\) over the rational prime 5. For their
product \(n=5\), the quotient \(1/n\) is real and nonintegral. Likewise \(i/n\) is purely
imaginary and nonintegral. The respective minus and plus products in~\eqref{eq:17} vanish.
This disproves the inference from vanishing to integrality with that choice of primes. The
example works with every rational prime split in the Gaussian field if both factors are
admitted. Choosing one prime over each completely split rational prime in~\eqref{eq:11}
ensures the needed coprimality, even for \(n=p^2\).

\subsection{The obstruction at fixed determinant}

Fix primitive columns \(r_i\) as in~\eqref{eq:40}. A difference of second columns at the
\emph{same} determinant is \((t_i r_i)_i\) with \(t_i\in J^2\). If its scaled norm is
\(O(X^{-1/4})\), then
\[
  |t_{i,v}|\ll X^{-1/4+\rho}\quad\text{for every }i,v .
\]
The norm of any nonzero \(t_i\) is bounded below by \(N(J^2)>0\), a contradiction for large
\(X\). There is therefore no nonzero step of the required size at fixed determinant.
Equation~\eqref{eq:41} removes the prime support before translation, and~\eqref{eq:42}
requires equality of the four determinants while leaving their common value free. The new
variable supplies an additional rank-one module. The congruence is retained because a fixed
integer multiple of the translation lattice preserves every admissible residue class.

\subsection{Scope of the finite checks}

The accompanying \texttt{verify.py} checks finite examples of the pair
identity, Gaussian ray classes as in Section~\ref{sec:10.1}, separation,
lattice volumes, quadric slicing and the complex coordinate formulas.
It also checks the polynomial identity~\eqref{eq:52}, finitely many
recurrence and Euler coefficients, and the exponent inequalities for
29 pairs \((d,m)\) with the length in~\eqref{eq:2}. These calculations
use integers and rational numbers. Separate numerical samples concern
distances and a first derivative. The uniform estimates, automorphic
inputs and global bound rest on the proofs and references above.

\begin{samepage}
\section*{Author contributions and AI disclosure}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.
\par
\end{samepage}


\begin{thebibliography}{BHMM}

\bibitem[A1]{AssingI}
E.~Assing,
\emph{On sup-norm bounds part I: Ramified Maa{\ss} newforms over number fields},
J. Eur. Math. Soc. \textbf{26} (2024), no.~5, 1559--1609.
\doi{10.4171/JEMS/1444}.
\href{https://arxiv.org/abs/1710.00362}{arXiv:1710.00362}.

\bibitem[A2]{AssingII}
E.~Assing,
\emph{On sup-norm bounds part II: \(\mathrm{GL}(2)\) Eisenstein series},
Forum Math. \textbf{31} (2019), no.~4, 971--1006.
\doi{10.1515/forum-2018-0014}.
\href{https://arxiv.org/abs/1710.00363}{arXiv:1710.00363}.

\bibitem[BB]{BB}
V.~Blomer and F.~Brumley,
\emph{On the Ramanujan conjecture over number fields},
Ann. of Math. (2) \textbf{174} (2011), no.~1, 581--605.
\doi{10.4007/annals.2011.174.1.18}.
\href{https://arxiv.org/abs/1003.0559}{arXiv:1003.0559}.

\bibitem[BHMM]{BHMM}
V.~Blomer, G.~Harcos, P.~Maga and D.~Mili\'cevi\'c,
\emph{The sup-norm problem for \(\mathrm{GL}(2)\) over number fields},
J. Eur. Math. Soc. \textbf{22} (2020), no.~1, 1--53.
\doi{10.4171/JEMS/916}.
\href{https://arxiv.org/abs/1605.09360}{arXiv:1605.09360}.

\bibitem[BHM]{BHM}
V.~Blomer, G.~Harcos and D.~Mili\'cevi\'c,
\emph{Bounds for eigenforms on arithmetic hyperbolic 3-manifolds},
Duke Math. J. \textbf{165} (2016), no.~4, 625--659.
\doi{10.1215/00127094-3166952}.
\href{https://arxiv.org/abs/1401.5154}{arXiv:1401.5154}.

\bibitem[Br]{Br}
F.~Brumley,
\emph{Effective multiplicity one on \(\mathrm{GL}_n\) and narrow zero-free regions
for Rankin--Selberg \(L\)-functions},
Amer. J. Math. \textbf{128} (2006), no.~6, 1455--1474.
\doi{10.1353/ajm.2006.0042}.

\bibitem[CS]{CS}
W.~Casselman and J.~Shalika,
\emph{The unramified principal series of \(p\)-adic groups. II.
The Whittaker function},
Compositio Math. \textbf{41} (1980), no.~2, 207--231.
\href{https://www.numdam.org/item/CM_1980__41_2_207_0/}{NUMDAM}.

\bibitem[GJ]{GJ}
S.~Gelbart and H.~Jacquet,
\emph{Forms of \(\mathrm{GL}(2)\) from the analytic point of view},
in \emph{Automorphic Forms, Representations and \(L\)-Functions}
(A.~Borel and W.~Casselman, eds.), Proc. Sympos. Pure Math. \textbf{33},
part~1, Amer. Math. Soc., Providence, RI, 1979, 213--251.
\doi{10.1090/pspum/033.1/546600}.

\bibitem[HT]{HT}
G.~Harcos and N.~Templier,
\emph{On the sup-norm of Maass cusp forms of large level. III},
Math. Ann. \textbf{356} (2013), no.~1, 209--216.
\doi{10.1007/s00208-012-0844-7}.
\href{https://arxiv.org/abs/1110.4897}{arXiv:1110.4897}.

\bibitem[IS]{IS}
H.~Iwaniec and P.~Sarnak,
\emph{\(L^\infty\) norms of eigenfunctions of arithmetic surfaces},
Ann. of Math. (2) \textbf{141} (1995), no.~2, 301--320.
\doi{10.2307/2118522}.

\bibitem[JL]{JL}
H.~Jacquet and R.~P. Langlands,
\emph{Automorphic Forms on \(\mathrm{GL}(2)\)},
Lecture Notes in Mathematics \textbf{114}, Springer-Verlag, Berlin, 1970.
\doi{10.1007/BFb0058988}.

\bibitem[JPSS]{JPSS}
H.~Jacquet, I.~I. Piatetskii-Shapiro and J.~A. Shalika,
\emph{Rankin--Selberg convolutions},
Amer. J. Math. \textbf{105} (1983), no.~2, 367--464.
\doi{10.2307/2374264}.

\bibitem[JS1]{JS}
H.~Jacquet and J.~A. Shalika,
\emph{On Euler products and the classification of automorphic representations~I},
Amer. J. Math. \textbf{103} (1981), no.~3, 499--558.
\doi{10.2307/2374103}.

\bibitem[JS2]{JSII}
H.~Jacquet and J.~A. Shalika,
\emph{On Euler products and the classification of automorphic forms~II},
Amer. J. Math. \textbf{103} (1981), no.~4, 777--815.
\doi{10.2307/2374050}.

\bibitem[K1]{Koy}
S.-Y.~Koyama,
\emph{\(L^\infty\)-norms of eigenfunctions for arithmetic hyperbolic 3-manifolds},
Duke Math. J. \textbf{77} (1995), no.~3, 799--817.
\doi{10.1215/S0012-7094-95-07724-2}.

\bibitem[K2]{KoyCorr}
S.-Y.~Koyama,
\emph{Correction to ``\(L^\infty\)-norms of eigenfunctions for arithmetic
hyperbolic 3-manifolds,'' Duke Math. J. 77 (1995), 799--817},
Duke Math. J. \textbf{165} (2016), no.~2, 413--415.
\doi{10.1215/00127094-3481590}.

\bibitem[MV]{MV}
P.~Michel and A.~Venkatesh,
\emph{The subconvexity problem for \(\mathrm{GL}_2\)},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{111} (2010), 171--271.
\doi{10.1007/s10240-010-0025-8}.
\href{https://arxiv.org/abs/0903.3591}{arXiv:0903.3591}.

\bibitem[PW1]{PWmod}
Qian Peng and Peiwei Wu,
\emph{Breaking the 5/24 Sup-Norm Barrier for Hecke--Maass Cusp Forms on the Full Modular Surface},
preprint, Zenodo, January~1, 2027.
\doi{10.5281/zenodo.25874409}.

\bibitem[PW2]{PWquat}
Qian Peng and Peiwei Wu,
\emph{Breaking the 5/24 Sup-Norm Barrier on Compact Arithmetic Quaternion Surfaces},
preprint, Zenodo, January~1, 2027.
\doi{10.5281/zenodo.25876617}.

\bibitem[PW3]{PWhilbert}
Qian Peng and Peiwei Wu,
\emph{Breaking the 5/24 Sup-Norm Barrier for Hilbert Modular Cusp Forms over Totally Real Fields},
preprint, Zenodo, January~1, 2027.
\doi{10.5281/zenodo.25878310}.

\bibitem[R]{R}
D.~Ramakrishnan,
\emph{Modularity of the Rankin--Selberg \(L\)-series, and multiplicity one
for \(\mathrm{SL}(2)\)},
Ann. of Math. (2) \textbf{152} (2000), no.~1, 45--111.
\doi{10.2307/2661379}.
\href{https://arxiv.org/abs/math/0007203}{\nolinkurl{arXiv:math/0007203}}.

\bibitem[Sh1]{Sh}
F.~Shahidi,
\emph{On certain \(L\)-functions},
Amer. J. Math. \textbf{103} (1981), no.~2, 297--355.
\doi{10.2307/2374219}.

\bibitem[Sh2]{ShII}
F.~Shahidi,
\emph{On the Ramanujan conjecture and finiteness of poles for certain
\(L\)-functions}, Ann. of Math. (2) \textbf{127} (1988), no.~3, 547--584.
\doi{10.2307/2007005}.

\end{thebibliography}
\end{document}